\documentclass[11pt]{article}
\usepackage[margin=1.1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[expansion=false]{microtype}
\usepackage{longtable,booktabs,array}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\pr}{\mathbb P}
\newcommand{\E}{\mathbb E}
\newcommand{\F}{\mathbb F}
\newcommand{\cP}{\mathcal P}
\newcommand{\eps}{\varepsilon}
\newcommand{\TV}{\mathrm{TV}}
\newcommand{\Unif}{\mathrm{Unif}}

\title{Improved counterexamples to the Erd\H{o}s--Hajnal conjecture\\ and tightness of the Fox--Sudakov bound}
\author{
Jorik Jooken%
\thanks{Mathematical Institute, Leiden University, 2333 CA Leiden,
the Netherlands.\\ E-mail:
\protect\href{mailto:j.jooken@math.leidenuniv.nl}
{\protect\mbox{\protect\nolinkurl{j.jooken@math.leidenuniv.nl}}}}
\thanks{Department of Computer Science, KU Leuven Kulak, 8500 Kortrijk,
Belgium.\\ E-mail:
\protect\href{mailto:jorik.jooken@kuleuven.be}
{\protect\mbox{\protect\nolinkurl{jorik.jooken@kuleuven.be}}}}
}
\date{}

\begin{document}
\sloppy
\maketitle

\begin{abstract}
Dai, Ma, Wang and Zhao recently disproved the Erd\H{o}s--Hajnal conjecture: for every graph
$H$ from a large family, which contains all cycles of length at least seven and almost all trees,
they constructed $n$-vertex graphs without an induced copy of $H$ whose cliques and independent
sets have size at most $\exp((\log n)^{99/100})$. This raises the question of how large cliques and
independent sets must be for these graphs $H$. We give two answers.

First, we improve the bound to $\exp\big(O((\log n)^{2/3}(\log\log n)^{1/3})\big)$. Together with
the general lower bound of Buci\'c, Nguyen, Scott and Seymour, this places the optimal exponent of
$\log n$ between $1/2$ and $2/3$. Second, we show that the asymmetric Erd\H{o}s--Hajnal theorem of Fox and
Sudakov is tight. It states that $\log\alpha(G)\cdot\log\omega(G)\ge c_H\log n$ for every $n$-vertex graph $G$ that has no
induced copy of $H$ and is neither complete nor edgeless. For all $H$ in the family above we construct graphs that attain this bound up to a constant factor,
with $\log\alpha(G)=O((\log n)^x)$ and $\log\omega(G)=O((\log n)^{1-x})$ for any fixed $0<x<1/3$.

As a consequence, for almost every tree $T$ the chromatic number of graphs without an induced copy of
$T$ can be as large as $\omega^{\Omega(\sqrt{\log\omega/\log\log\omega})}$, where $\omega$ is the clique number. The same holds
for graphs without induced cycles of length at least seven, a class that is known to be $\chi$-bounded. We
also obtain quantitative bounds for R\"odl's theorem and for tournaments.
\end{abstract}

\section{Introduction}

\subsection{The Erd\H{o}s--Hajnal conjecture}
For a graph $G$ let $\alpha(G)$ and $\omega(G)$ denote the largest sizes of
an independent set and of a clique. A graph is \emph{$H$-free} if it has no
induced subgraph isomorphic to $H$. All logarithms are binary unless written
$\ln$. Ramsey's theorem gives $\max\{\alpha(G),\omega(G)\}\ge\frac12\log n$
for every $n$-vertex graph $G$, and random graphs show that this is sharp up to a
constant factor. Erd\H{o}s and Hajnal~\cite{EH77,EH} conjectured that
forbidding any fixed induced subgraph changes this dramatically: for every
graph $H$ there should be $c(H)>0$ such that every $H$-free graph $G$ on $n$
vertices satisfies $\max\{\alpha(G),\omega(G)\}\ge n^{c(H)}$. See
\cite{Chudnovsky} for a survey.

Two general lower bounds are known. Erd\H{o}s and Hajnal~\cite{EH} proved that
$\max\{\alpha(G),\omega(G)\}\ge\exp(c_H\sqrt{\log n})$ for every $H$-free graph $G$, and Buci\'c, Nguyen, Scott and
Seymour~\cite{BNSS} improved this to
\begin{equation*}\tag{BNSS}\label{eq:BNSS}
 \max\{\alpha(G),\omega(G)\}\ge\exp\big(c_H\sqrt{\log n\log\log n}\big).
\end{equation*}
Fox and Sudakov~\cite[Theorem~1.9]{FS09} found an asymmetric version of the first bound. In an equivalent form it says that for every $H$ there is
$c_H>0$ such that every $H$-free graph $G$ on $n\ge2$ vertices satisfies
\begin{equation*}\tag{FS}\label{eq:FS}
 \log\alpha(G)\cdot\log\omega(G)\ge c_H\log n ,
\end{equation*}
unless $G$ is complete or edgeless. So if the independent sets of $G$ are small, then its cliques must be correspondingly
larger.

\subsection{The conjecture is false}
Dai, Ma, Wang and Zhao~\cite{DMWZ} disproved the conjecture. Their proof is based on
the following notion.

\begin{definition}\label{def:rotation}
Let $G$ be a graph. Three distinguishable tokens are placed on the vertices of
an independent set of size three. A \emph{slide} moves one token along an
edge of $G$ to a vertex that is not adjacent to, and different from, the two
vertices occupied by the other tokens; thus the occupied vertices always form
an independent set of size three. A \emph{rotation} is a sequence of slides
after which the tokens occupy the original three vertices, but have been
permuted cyclically. A graph is \emph{rotation-free} if it admits no rotation.
\end{definition}

For example, the cycle $C_7$
with vertices $0,\dots,6$ admits a rotation: with tokens on $0,2,4$, the slides
$4\to5$, $2\to3$, $0\to1$, $5\to6$, $3\to4$, $1\to2$, $6\to0$ move the tokens
from $(0,2,4)$ to $(2,4,0)$. By~\cite[Corollary~1.3]{DMWZ}, every cycle of
length at least seven and almost every tree admits a rotation. Paths do not, since tokens on
a path cannot pass each other. A rotation in an induced subgraph of $G$ is also a rotation in $G$. So
every graph that contains an induced $C_7$ admits a rotation, which includes almost all graphs, and a
rotation-free graph is $H$-free for every $H$ that admits a rotation. For every large $n$ the authors of~\cite{DMWZ}
constructed a rotation-free graph $G$ on $n$ vertices with
\[
 \max\{\alpha(G),\omega(G)\}<\exp\big((\log n)^{99/100}\big).
\]
So the conjecture fails for every $H$ that admits a rotation, and hence for almost every graph $H$. The authors
of~\cite{DMWZ} also announced that a modification of their proof works for the cycle $C_6$, which does not admit a rotation and to
which our results do not apply. On the other hand, the conjecture is true for paths and for cycles of length at most five; see~\cite{DMWZ} for references.

Several related conjectures fall with it. Fox and Sudakov~\cite{FS08} conjectured polynomial bounds in a theorem of R\"odl~\cite{Rodl}, which finds a large
induced subgraph of very small or very large density in every $H$-free graph; this
is equivalent to the Erd\H{o}s--Hajnal conjecture for the same~$H$ by a theorem of Buci\'c, Fox and Pham~\cite{BFP}. Alon, Pach and
Solymosi~\cite{APS} showed that the conjecture is equivalent to its analogue for transitive
subtournaments of tournaments. For colouring the situation is more subtle. Gy\'arf\'as~\cite{Gyarfas} and Sumner~\cite{Sumner} conjectured that for every tree $T$
the chromatic number of a $T$-free graph is bounded by a function of its clique number. A proof of this
conjecture, verified in Lean, was announced recently~\cite{HIMS}. A
stronger conjecture~\cite{ScottSeymour} asked for a polynomial function; as noted in~\cite{DMWZ}, it is false for every tree
that admits a rotation, because the graphs $G$ above satisfy $\chi(G)\ge n/\alpha(G)=n^{1-o(1)}$ and
$\omega(G)=n^{o(1)}$.

After these negative answers the natural questions are quantitative. How small can
$\alpha$ and $\omega$ be in an $H$-free graph? Are the general bounds \eqref{eq:BNSS} and~\eqref{eq:FS} close to the truth?
And how badly do the related statements fail?

\subsection{Results}
Our first result concerns the maximum of $\alpha$ and $\omega$.

\begin{theorem}\label{thm:main}
For every sufficiently large $n$, with $N=\log n$, there is a rotation-free
graph $G$ on $n$ vertices with
\[
 \log\alpha(G)=O\big((N/\log N)^{1/3}\big)\qquad\text{and}\qquad
 \log\omega(G)=O\big(N^{2/3}(\log N)^{1/3}\big).
\]
\end{theorem}

\begin{corollary}\label{cor:main}
Let $H$ be a graph that admits a rotation, for instance a cycle of length at
least seven. For every large $n$ there is an $H$-free graph $G$ on $n$ vertices
with $\max\{\alpha(G),\omega(G)\}\le\exp\big(O((\log n)^{2/3}(\log\log
n)^{1/3})\big)$. Together with~\eqref{eq:BNSS}, the largest $c$ for which every
$H$-free graph $G$ on $n$ vertices satisfies $\log\max\{\alpha(G),\omega(G)\}\ge(\log
n)^{c-o(1)}$ lies in $[1/2,2/3]$.
\end{corollary}

By taking complements, the same holds if the complement of $H$ admits a rotation.

The graphs in Theorem~\ref{thm:main} are very asymmetric, and the product of the two bounds is
$O(\log n)$. So they show that the bound~\eqref{eq:FS} of Fox and Sudakov is attained up to a constant
factor. In fact, our construction has a free parameter and gives a whole range of such graphs.

\begin{theorem}\label{thm:tradeoff}
For every integer $\zeta\ge0$ there are constants $C$ and $a_0$ such that the following holds for all
integers $a\ge a_0$ and $M$ with $Ca^2\log a\le M\le a^{5+\zeta}$. For every $n\le2^{aM}$ there is a
rotation-free graph $G$ on $n$ vertices with
\[
 \alpha(G)\le2^{4a+1}\qquad\text{and}\qquad\omega(G)\le2^{CM} .
\]
\end{theorem}

In particular, for every fixed $x\in(0,\frac13)$ and every large $n$ there are rotation-free graphs on $n$ vertices with
$\log\alpha=O((\log n)^x)$ and $\log\omega=O((\log n)^{1-x})$: take $a=\lceil(\log n)^x\rceil$,
$M=\lceil(\log n)^{1-x}\rceil$ and $\zeta$ large. Theorem~\ref{thm:main} is, up to powers of $\log\log n$, the case
$x=\frac13$. To state the consequence for~\eqref{eq:FS}, let $r_H(s,t)$ be the largest number of vertices of an
$H$-free graph $G$ with $\alpha(G)<s$ and $\omega(G)<t$. This is the off-diagonal Ramsey number, less one, restricted to $H$-free
graphs, and \eqref{eq:FS} says that $\log r_H(s,t)\le C_H\log s\,\log t$ for all $s,t\ge2$.

\begin{theorem}\label{thm:tight}
Let $H$ be a graph that admits a rotation, and let $\zeta\ge3$ be an integer. Then
\[
 \log r_H(s,t)=\Theta\big(\log s\,\log t\big)
\]
for all large $s$ and all $t$ with $C(\log s)^2\log\log s\le\log t\le(\log s)^\zeta$. Here $C$ and the
implicit constants depend only on $H$ and $\zeta$.
\end{theorem}

If the complement of $H$ admits a rotation, then the same holds with $s$ and $t$ exchanged. Almost every graph $H$ contains
both $C_7$ and its complement as induced subgraphs, so for almost every $H$ the theorem of Fox and Sudakov is
tight in both directions, in the corresponding ranges. Theorem~\ref{thm:tight} also shows that the factor
$\log\log n$ that~\eqref{eq:BNSS} gains over the bound of Erd\H{o}s and Hajnal has no analogue for the
product $\log\alpha\cdot\log\omega$.

For the chromatic number we obtain the following.

\begin{corollary}\label{cor:chi}
There is a constant $c>0$ such that for every sufficiently large integer $w$ there is a rotation-free graph $G$ with $\omega(G)=w$ and
\[
 \chi(G)\ \ge\ \exp\bigg(c\,\frac{(\log w)^{3/2}}{(\log\log w)^{1/2}}\bigg)=w^{\Omega(\sqrt{\log w/\log\log w})} .
\]
\end{corollary}

These graphs $G$ are $T$-free for almost every tree $T$, and they contain no induced cycle of length at least
seven. For every $\ell$, the graphs without induced cycles of length at least $\ell$ are $\chi$-bounded, that is, their
chromatic number is bounded by a function of the clique number. This was conjectured by Gy\'arf\'as~\cite{Gyarfas87} and proved by Chudnovsky, Scott
and Seymour~\cite{CSS}. For $\ell\ge7$ this function cannot be a polynomial. Indeed, the graphs of~\cite{DMWZ} satisfy
$\log\chi=\Omega((\log\omega)^{100/99})$, and Corollary~\ref{cor:chi} improves the exponent $100/99$ to
$3/2-o(1)$. The same applies to $T$-free graphs. In contrast, graphs without an induced path on five vertices have polynomially bounded chromatic
number~\cite{NguyenP5}.

Section~\ref{sec:conseq} contains the proofs of Theorem~\ref{thm:tight} and Corollary~\ref{cor:chi}, and the
corresponding bounds for R\"odl's theorem (Corollary~\ref{cor:rodl}) and for tournaments
(Corollary~\ref{cor:tournaments}).

\begin{remark}\label{rem:formal}
All theorems and corollaries of this paper have been
formalized in the proof assistant Lean~4 with its library Mathlib, without any
additional assumptions. The only exception is the second statement of Corollary~\ref{cor:main}, which uses the lower
bound~\eqref{eq:BNSS} from the literature. The formalization includes a proof of the
bound~\eqref{eq:FS} of Fox and Sudakov, and of the facts that every cycle of length at least seven admits a rotation and that
almost every graph and its complement admit a rotation. Other results that we quote from the literature, such as
R\"odl's theorem that $\delta_H(\eps)>0$ in Section~\ref{sec:conseq}, are not part of
the formalization. The formal proof follows the paper, up to the values of
some constants and minor technical variations.
\end{remark}

\subsection{Overview of the construction}
We use the same overall strategy as~\cite{DMWZ}, which we now describe in our
setting. Throughout, $a$ is a large integer, and we will have $\log\alpha=O(a)$.

\paragraph{Words and agreement sets.} The vertices are \emph{words}
$x\in[m]^d$, that is, strings of $d$ \emph{letters} from the alphabet $[m]$,
indexed by \emph{coordinates} $i\in[d]$. The \emph{agreement set} of two words
is $S(x,y)=\{i:x_i=y_i\}$. Whether $x$ and $y$ are adjacent depends on
$S(x,y)$ and on random data attached to the words. The agreement sets of three
words form a \emph{sunflower} (Lemma~\ref{lem:sunflower}): they have a common
pairwise intersection $C$, and the parts outside $C$, the \emph{petals}, are
disjoint. Rotation-freeness will follow once every independent triple has a
very special shape: two of its agreement sets are equal and strictly contained
in the third (Lemma~\ref{lem:triple}).

\paragraph{Query forests.} An agreement set $S$ is assigned a \emph{label}
by a deterministic procedure, its \emph{route}: a first query $S\cap R_0$
selects one of $a^{20}$ trees, and then at each node $\nu$ the answer $S\cap
R_\nu$ to a set query $R_\nu\subseteq[d]$ selects a child. Two words can be
nonadjacent only if their agreement set reaches a \emph{marked} label at the
right size; such agreement sets are called \emph{active}. The union of the queries on the route is the \emph{region} of the
label. Each word has an \emph{image} under the label: random bits, random
binary vectors and a random matrix indexed by the region. Nonadjacency requires
the images of the two words to be paired by an involution that flips bits,
adds a code of $S$ and transposes a submatrix. The forest makes sure that in an
independent triple at most one petal is met by a query before the routes
separate, and the transposition and the codes rule out the remaining shapes.

\paragraph{The density lemma and the main obstacles.} The clique number is
controlled by a container argument (Section~\ref{sec:proof}), which needs a
density lemma (Lemma~\ref{lem:density}): every large set of words contains a
word with many nonneighbours in it. Its proof extends a large \emph{fibre}
(the set of words with given letters on a set $I$ of coordinates) by an active
set $I\cup J_p$ and shows that the images of the words in the fibre under its label $p$
cannot all avoid being paired. Three difficulties had to be overcome to reach
the exponent $2/3$.
\begin{enumerate}
\item \emph{Uniform projections.} The pairing argument needs the images of
words to be nearly uniform, even though the letters of a random word in a fibre
may be strongly correlated. In our construction there are $R$ random
\emph{tables}. Every label has a \emph{colour}, and every word chooses,
independently for each colour, one table that defines its images under the
labels of that colour. The matrix entries are drawn from small \emph{palettes}
attached to the letters.
Averaged over the tables, the image of any sufficiently spread distribution
of words is nearly uniform (Lemma~\ref{lem:uniform}); the palettes keep the
transposition argument valid even between words using different tables.
\item \emph{Remembering earlier tests.} Nonadjacency also tests the
predecessors of the current agreement set. Instead of demanding equal images
for all of them, we compare short \emph{hashes}, evaluations of polynomials
encoding the images at random field elements. This is what makes slides
preserve the structure of independent triples (Lemma~\ref{lem:norotation}),
at a small cost in the density argument.
\item \emph{Adaptive reserves.} The density argument predicts a block of
letters from the image of a word, and must eventually recover letters of a
\emph{reserve}, a set of coordinates on which the word looks uniform. In our
argument the reserve starts with a few hundred coordinates and grows by the
coordinates used in each prediction, so that every prediction costs only a
bounded number of new coordinates. Failed attempts are repeated on fresh
coordinates, and an exponential potential prevents the queries from being
exhausted (Section~\ref{sec:profiles}).
\end{enumerate}
With these ingredients we get $\log\alpha=O(a)$, and the images have $\Theta(a^2\log a)$ bits. The
alphabet size $m$ must exceed the number of possible images, so we need
$\log m\ge Ca^2\log a$. Apart from this, $m$ can be chosen freely within wide limits. The random sampling at the end produces graphs with
$\log n\approx a\log m$ and $\log\omega=O(\log m)$. This is why the product $\log\alpha\cdot\log\omega$ is
always $O(\log n)$, as small as~\eqref{eq:FS} permits. The smallest possible choice, $\log m=\Theta(a^2\log a)$, makes $\alpha$ and $\omega$
as close to each other as this method allows and gives Theorem~\ref{thm:main}. In Section~\ref{sec:remarks} we explain why the full
transposition matrix limits the method to the exponent $2/3$.

\subsection{Organisation}
Section~\ref{sec:prelim} collects notation and elementary tools.
Section~\ref{sec:forest} defines the query forest, and
Section~\ref{sec:profiles} constructs the marks and the \emph{profiles}, the
families of active extensions used by the density argument.
Section~\ref{sec:graph} defines the random data and the graph, and
Section~\ref{sec:rotation} proves that it is rotation-free.
Sections~\ref{sec:uniform} and~\ref{sec:blocks} prove the uniformity lemma and
the block prediction lemma. Section~\ref{sec:density} proves the density
lemma, and Section~\ref{sec:proof} completes the proofs of Theorems~\ref{thm:main} and~\ref{thm:tradeoff}.
Section~\ref{sec:conseq} derives the consequences; it uses only the statements of these two theorems and can be read
independently. Section~\ref{sec:remarks} contains concluding remarks. Table~\ref{tab:terms}
lists the main terminology.

{\small
\begin{longtable}{>{\raggedright}p{3.1cm}p{9.4cm}l}
\caption{Terminology.}\label{tab:terms}\\
\toprule
Term & Meaning & Where\\\midrule\endfirsthead
\toprule Term & Meaning & Where\\\midrule\endhead
\bottomrule\endfoot
word, letter & element $x$ of $[m]^d$; its entry $x_i$ & \S\ref{sec:prelim}\\
agreement set & $S(x,y)=\{i:x_i=y_i\}$ & \S\ref{sec:prelim}\\
sunflower, core, petal & sets with a common pairwise intersection (core);
 the parts outside the core & Def.~\ref{def:sunflower}\\
root positions, root pairs & the $2000a$ coordinates of $R_0$, partitioned
 into $1000a$ pairs & \S\ref{sec:forest}\\
query, child index & the set $R_\nu$ at a node $\nu$; a point of $R_\nu$, naming
 a child & \S\ref{sec:forest}\\
route, label & the walk of a set $S$ through the forest; the leaf it reaches &
 \S\ref{sec:forest}\\
$K_p$, region $R_p$ & child indices on the route to $p$; $R_0$ and all queries on
 it & \S\ref{sec:forest}\\
marked, level, colour & a label may get one level in $\{s,\dots,4a+s\}$ and a
 colour in $[a^{10+\zeta}]$ & \S\ref{sec:forest}\\
active set & a set whose label is marked at its size & Def.~\ref{def:active}\\
$P_H$, $\cP(S)$ & marked labels with $K_p\subseteq H$; labels of active proper
 subsets of $S$ & Def.~\ref{def:active}\\
profile, candidate & $a^{10+\zeta}$ active extensions $I\cup J_p$, one of each colour,
 with $\cP(I\cup J_p)\subseteq P_I$ & Def.~\ref{def:profile}\\
datum, designated profile & a tuple $(\text{past},I,e,F_0)$; the profile fixed
 for it & \S\ref{sec:profiles}\\
selection, past & a label with one root position and four points of each query on
 its path; a sequence
 of selections & \S\ref{sec:profiles}\\
full node, incidental count, potential & $n_\nu\ge r/10$; $l_\nu$; $\Phi=\sum
 2^{l_\nu/4\ell}$ & \S\ref{sec:profiles}\\
table, palette & one of $R$ random row data sets; the sequence of symbols from
 which matrix entries are drawn & \S\ref{sec:graph}\\
signature, involution & $f_p(x)$; the map $\tau_S$ pairing signatures &
 \S\ref{sec:graph}\\
hash & $H_{B,D}(x)=P_{f_B(x)}(z_D(x))$ & \S\ref{sec:graph}\\
close pair, outgroup, base & in an independent triple: the pair with the larger
 agreement set, the third word, the smaller agreement set & \S\ref{sec:rotation}\\
spread & distribution with $\mu_J(v)\le2^{-b|J|}$ for all $J,v$ &
 \S\ref{sec:uniform}\\
class, group, free image & words with given letters on $I$ and given history;
 and also on $J_p$; the image outside $I\cup J_p$ & \S\ref{sec:blocks}\\
compatible, restricted side & tuples of signatures that pass~\eqref{eq:test} at a
 seed; the side of an orbit of $\tau$ on which every list misses a fifth of the
 seeds & \S\ref{sec:blocks}\\
fibre, heavy & words with given letters on $I$; mass at least $m^{-k}$ &
 \S\ref{sec:density}\\
reserve, good, violating pair & set $C$ on which $x$ looks uniform given
 conditions of mass at least $m^{-3k}$; a witness of failure & \S\ref{sec:density}\\
attempt, run, hit, fresh & stages of the density argument & \S\ref{sec:density}
\end{longtable}}

\section{Preliminaries}\label{sec:prelim}

\paragraph{Notation.} $[n]=\{1,\dots,n\}$. A \emph{word} is an element $x$ of
$[m]^d$, its entries $x_i$ are its \emph{letters}, and the \emph{agreement set} of two
words $x,y$ is $S(x,y)=\{i\in[d]:x_i=y_i\}$. For a word $x\in[m]^d$ and
$J\subseteq[d]$ we write $x_J$ for the restriction of $x$ to $J$. If $X$ is a
uniformly random element of a finite set $W$ of words, we write
$p_J(v)=\pr(X_J=v)$ and $p_J(v\mid w)=\pr(X_J=v\mid X_K=w)$ for disjoint $J,K$;
the set $K$ will be clear from context. The sets $J$ and $K$ may be empty, and
$p_\emptyset=1$. A \emph{fibre} of $W$ over $J$ is a
set $\{x\in W:x_J=v\}$, and its \emph{mass} is $p_J(v)$. For sets $A\subseteq
B$ we write $A\subsetneq B$ if $A\ne B$.

\begin{definition}\label{def:sunflower}
Three sets form a \emph{sunflower} if their pairwise intersections are equal.
This common intersection is the \emph{core}, and the part of each set outside
the core is its \emph{petal}. A coordinate in a petal is \emph{private} to
that set. Petals of different sets are disjoint.
\end{definition}

\begin{lemma}\label{lem:sunflower}
For any three words $x,y,z$ the sets $S(x,y)$, $S(x,z)$, $S(y,z)$ form a
sunflower whose core is the set of coordinates on which all three words agree.
\end{lemma}
\begin{proof}
A coordinate lies in two of the sets if and only if all three words agree
there.
\end{proof}

\begin{lemma}[elementary probability]\label{lem:prob}
\begin{enumerate}
\item[(a)] Let $Y$ be a sum of independent random variables with values in
$[0,\delta]$. Then $\E e^{Y/\delta}\le e^{(e-1)\E Y/\delta}$, and hence
$\pr(Y\ge t)\le e^{(e-1)\E Y/\delta-t/\delta}$.
\item[(b)] If $Y$ is a sum of independent indicator variables and
$\E Y=\mu$, then $\pr(Y\le\mu/2)\le e^{-\mu/8}$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) By convexity $e^{y/\delta}\le1+(e-1)y/\delta$ for $y\in[0,\delta]$, so
each factor of $\E e^{Y/\delta}$ is at most $1+(e-1)\E Y_i/\delta\le
e^{(e-1)\E Y_i/\delta}$. Then apply Markov's inequality. (b) If $Y_i$ is an
indicator variable, then $\E e^{-Y_i}=1-(1-e^{-1})\E Y_i\le e^{-(1-e^{-1})\E
Y_i}$. Hence $\pr(Y\le\mu/2)\le e^{\mu/2}\,\E e^{-Y}\le
e^{\mu/2-(1-e^{-1})\mu}\le e^{-\mu/8}$.
\end{proof}

\section{The query forest}\label{sec:forest}

\subsection{Parameters}
Fix an integer $\zeta\ge0$. It determines how large the alphabet may be; for the
proof of Theorem~\ref{thm:main} alone one can take $\zeta=0$. Let $a$ be a large integer.
Table~\ref{tab:param} lists the parameters. The alphabet size $m$ is a power of two that
satisfies
\[
 C_0a^2L\le\log m\le a^{5+\zeta},
\]
and is otherwise arbitrary. Here $C_0$ is a constant that depends only on $\zeta$ and is chosen in
Section~\ref{sec:density} so that~\eqref{eq:C0} holds. Up to the end of Section~\ref{sec:density}, all implicit constants may depend on
$\zeta$, but not on $a$, $m$ or $C_0$. Statements ``for large $a$'' mean for all $a$ larger than a constant that
depends only on $\zeta$ and $C_0$; this is not circular, since the choice of $C_0$ does not depend on
$a$. The upper bound on $\log m$ is used only in Sections~\ref{sec:uniform} and~\ref{sec:blocks}, in
union bounds over letters and words and in the covering argument for Lemma~\ref{lem:block}, and the lower bound only in Sections~\ref{sec:density}
and~\ref{sec:proof}.

\begin{table}[h]
\centering\small
\begin{tabular}{lll}
\toprule
Symbol & Value & Role\\\midrule
$L$ & $\lceil\log a\rceil$ & \\
$k$ & $100$ & slack in the density lemma\\
$r$ & $10^{12}(1+\zeta)a$ & size of a tree query\\
$\ell$ & $400+2\zeta$ & depth of the trees\\
$\delta_0$ & $500+2\zeta$ & maximum degree of the query polynomials\\
$s$ & $1+4\ell$ & number of new coordinates in an active extension\\
$\beta$ & $a^{60(1+\zeta)}$ & size of the matrix alphabet\\
$P$ & least power of two with $P\ge2r$ & size of the field for the queries\\
$d$ & $2P^2$ & number of coordinates\\
$u$ & $2000a+\ell r$ & size of a region\\
$D_*$ & $a+4k$ & strict upper bound on $|I|$ for the sets $I$ to be extended\\
$m$ & $C_0a^2L\le\log m\le a^{5+\zeta}$ & alphabet size ($C_0$ fixed in \S\ref{sec:density})\\
\bottomrule
\end{tabular}
\caption{Parameters.}\label{tab:param}
\end{table}

\subsection{Coordinates, queries and routes}
Inside $[d]$ we fix two disjoint sets: the set $R_0$ of $2000a$ \emph{root
positions}, partitioned into $1000a$ \emph{root pairs}, and a copy $\Pi$ of the
plane $\F_P^2$. This is possible since $d\ge P^2+2000a$.

\paragraph{Trees.} The forest consists of $a^{20}$ rooted trees, indexed by the
cyclic group $\Gamma=\mathbb Z/a^{20}\mathbb Z$. Every tree has depth $\ell$, and
every nonleaf node has $r$ children. The total number of nodes is at most
$2a^{20}r^\ell\le a^{421+2\zeta}$ for large $a$.

\paragraph{Queries.} Assign to the nonleaf nodes pairwise different
polynomials of degree at most $\delta_0$ over $\F_P$; there are $P^{\delta_0+1}>a^{421+2\zeta}$
such polynomials. The \emph{query} $R_\nu$ of a nonleaf node $\nu$ is a set of
$r$ points on the graph $\{(t,f_\nu(t)):t\in\F_P\}\subseteq\Pi$ of its
polynomial $f_\nu$, chosen to avoid the queries of all ancestors of $\nu$. This is
possible since the graph has $P\ge2r$ points and meets each of the fewer than
$\ell$ queries of ancestors in at most $\delta_0$ points, and $\delta_0\ell\le r$. The children of $\nu$ are identified
with the points of $R_\nu$, called \emph{child indices}.

\begin{lemma}\label{lem:queries}
Queries of distinct nonleaf nodes meet in at most $\delta_0$ points. Queries on
one branch are pairwise disjoint, and all queries are disjoint from $R_0$.
\end{lemma}
\begin{proof}
Two distinct polynomials of degree at most $\delta_0$ agree in at most $\delta_0$
points.
\end{proof}

\paragraph{Choice functions.} For every nonleaf node $\nu$ and nonempty
$E\subseteq R_\nu$ we choose a point $\phi_\nu(E)\in E$.

\begin{lemma}\label{lem:choice}
The choice functions can be chosen such that for every nonleaf node $\nu$,
every $E\subseteq R_\nu$, every $j\in R_\nu\setminus E$ and every
$U\subseteq R_\nu\setminus(E\cup\{j\})$ with $|U|\ge r/4$ there is a set
$D\subseteq U$ of three points with $\phi_\nu(E\cup\{j\}\cup D)=j$.
\end{lemma}
\begin{proof}
Choose every $\phi_\nu(E)$ independently and uniformly in $E$. For fixed
$\nu,E,j,U$ the sets $E\cup\{j\}\cup D$, $D\in\binom U3$, are distinct, and each
has at most $r$ elements, so the property fails with probability at most
$(1-1/r)^{\binom{r/4}3}\le\exp(-\binom{r/4}3/r)=\exp(-\Omega(r^2))$. This beats
the number of choices of $\nu,j,E,U$, which is at most $a^{421+2\zeta}\cdot r\cdot4^r$.
\end{proof}

\paragraph{The tree selector.} Fix weights $w_e\in\Gamma$ for the root
positions $e\in R_0$, and put $\psi(E)=\sum_{e\in E}w_e$ for $E\subseteq R_0$.

\begin{lemma}\label{lem:weights}
The weights can be chosen such that for every set $\mathcal F$ of at most
$a/100$ trees, fewer than $a$ root pairs $\{e,e'\}$ satisfy $w_e-w_{e'}\in
\mathcal F-\mathcal F=\{\gamma-\gamma':\gamma,\gamma'\in\mathcal F\}$.
\end{lemma}
\begin{proof}
Choose the weights independently and uniformly. For fixed $\mathcal F$ and $a$
fixed root pairs, the differences $w_e-w_{e'}$ are independent and uniform, and
$|\mathcal F-\mathcal F|\le a^2$, while $|\Gamma|=a^{20}$, so all of them lie in $\mathcal F-\mathcal F$
with probability at most $(a^{-18})^a$. The number of choices is at most
$(1+a^{20})^{\lceil a/100\rceil}2^{1000a}$, and
$(1+a^{20})^{\lceil a/100\rceil}2^{1000a}a^{-18a}=o(1)$.
\end{proof}

\paragraph{Routes and labels.} Let $S\subseteq[d]$. The \emph{route} of $S$
starts at the root of the tree $\psi(S\cap R_0)$. At a nonleaf node $\nu$ it
moves to the child $\phi_\nu(S\cap R_\nu)$, and it stops unsuccessfully if
$S\cap R_\nu=\emptyset$. If the route reaches a leaf $p$, then $p$ is the
\emph{label} $p(S)$ of $S$. A label thus specifies a tree and a path from its
root to a leaf, and we identify labels with leaves. For a label $p$ let $K_p$ be
the set of the $\ell$ child indices on its path; they are distinct, since the
queries on a path are pairwise disjoint. Let $R_p$, the \emph{region} of $p$, be the union of $R_0$ and the
$\ell$ queries on its path. Then $|R_p|=u$, and $K_p\subseteq S$ whenever
$p(S)=p$.

\subsection{Marks and profiles}
\begin{definition}\label{def:active}
A \emph{marking} gives some labels $p$ a \emph{level} $\lambda(p)\in\{s,\dots,
4a+s\}$ and a \emph{colour} $\gamma(p)\in[a^{10+\zeta}]$; the other labels are
\emph{unmarked}. A set $S$ is \emph{active} if its label $p(S)$ is defined,
marked and $\lambda(p(S))=|S|$. For $H\subseteq[d]$ let $P_H$ be the set of
marked labels $p$ with $K_p\subseteq H$, and for a set $S$ let $\cP(S)$ be the
set of labels of active proper subsets of $S$.
\end{definition}

Since a label has only one level, distinct active sets with the same label
have the same size; in particular distinct comparable active sets have
different labels. Different labels may have the same colour.

\begin{definition}\label{def:profile}
Let $I\subseteq[d]$ with $|I|<D_*$. A \emph{profile} for $I$ is a family of
$a^{10+\zeta}$ marked labels $p$, the \emph{candidates}, one of each colour,
together with sets $J_p\subseteq[d]\setminus I$ with $|J_p|=s$, such that each
$S_p=I\cup J_p$ is active with label $p$ and $\cP(S_p)\subseteq P_I$. We also
require that each $J_p$ consists of one root position and four points of each query on
the path of $p$. We write $A$ for the union of the sets $J_p$. Then
$|A|\le P^2+2000a\le0.6d$.
\end{definition}

\section{Constructing profiles}\label{sec:profiles}

The density argument constructs many profiles one after another, and needs
each new profile to use fresh coordinates of the queries. This section shows
that this is possible.

\subsection{Pasts and permitted points}
A \emph{selection} consists of a label $p$, a root position, and for each
nonleaf node $\nu$ on the path of $p$ a set of four points of $R_\nu$, called the
\emph{quadruple} of $\nu$; the child index at which the path leaves $\nu$ is one
of them. We say that these four points are \emph{selected at} $\nu$.
A \emph{past} is a finite sequence of selections. For a past and a nonleaf node
$\nu$ let $n_\nu$ be the number of points selected at $\nu$ (four per selection
whose path visits $\nu$), and let $l_\nu$, the \emph{incidental count}, be the
number of points of $R_\nu$ that were selected at other nodes; both are counted
with multiplicity. Put
\[
 W_\nu=2^{l_\nu/(4\ell)},\qquad\Phi=\sum_\nu W_\nu ,
\]
where the sum is over all nonleaf nodes.
A node is \emph{full} if $n_\nu\ge r/10$. A point $z$ of $R_\nu$ is \emph{hot at
$\nu$} if $\sum_{\mu\ne\nu:\ z\in R_\mu}W_\mu>20\delta_0\Phi/r$.

\begin{definition}\label{def:permitted}
Let a past, a set $I$ with $|I|<D_*$ and a set $F\subseteq[d]$ with
$|F|\le240a$ be given. A point $z\in R_\nu$ is \emph{permitted at $\nu$} if it
was not selected at any node in the past, does not lie in $I\cup F$ and is not hot at $\nu$.
A selection with label $p$ and root position $e$ is \emph{permitted} if all
points of its quadruples are permitted at their nodes, $e\notin I$, the tree
containing $p$ is $\psi((I\cap R_0)\cup\{e\})$, and no nonleaf node on the path of
$p$ is full. A past is \emph{admissible} if each of its selections is permitted
with respect to the preceding ones (for some $I$ and $F$).
\end{definition}

\begin{lemma}\label{lem:potential}
Every admissible past with at most $30a^2$ selections satisfies $l_\nu<r/10$
for all $\nu$ and has fewer than $a/100$ full nodes. At every node at most
$r/20$ points are hot.
\end{lemma}
\begin{proof}
The number of full nodes is at most $30a^2\cdot4\ell\cdot10/r<a/100$. By
Lemma~\ref{lem:queries},
\[
 \sum_{z\in R_\nu}\sum_{\mu\ne\nu:\,z\in R_\mu}W_\mu=\sum_{\mu\ne\nu}W_\mu|R_\nu\cap
 R_\mu|\le\delta_0\Phi,
\]
so at most $\delta_0\Phi/(20\delta_0\Phi/r)=r/20$ points of $R_\nu$ are hot.

Now append a permitted selection. Each $l_\mu$ increases by some
$\Delta_\mu\in[0,4\ell]$, since the selection has $4\ell$ nonroot points. If $z$
is one of these points, selected at $\nu$, then it contributes to $\Delta_\mu$
exactly for the nodes $\mu\ne\nu$ with $z\in R_\mu$. Since $z$ is not hot at $\nu$,
summing over the $4\ell$ points gives
$\sum_\mu W_\mu\Delta_\mu\le4\ell\cdot20\delta_0\Phi/r$. By convexity
$2^{\Delta/(4\ell)}\le1+\Delta/(4\ell)$ on $[0,4\ell]$, so the new potential is
at most $\Phi+\sum_\mu W_\mu\Delta_\mu/(4\ell)\le(1+20\delta_0/r)\Phi$. The empty
past has $\Phi\le a^{421+2\zeta}$. Since $W_\nu\le\Phi$, after at most $30a^2$
selections we have for every $\nu$
\[
 l_\nu\le4\ell\log\Phi\le4\ell\big((421+2\zeta)\log a+30a^2\cdot20\delta_0\log
 e/r\big)<r/10,
\]
where the last step holds for large $a$ because
$4\ell\cdot600\,\delta_0\log e\le7\cdot10^8(1+\zeta)^2$ and hence the second term is at most
$7\cdot10^{-4}(1+\zeta)a$.
\end{proof}

\subsection{Spread subtrees}
\begin{lemma}\label{lem:subtree}
Let an admissible past with at most $30a^2$ selections, $I$, $F$ as in
Definition~\ref{def:permitted}, and a root position $e\notin I$ be given such that
the root of the tree $\psi((I\cap R_0)\cup\{e\})$ is not full. Then there is a
family of permitted selections with root position $e$, one for every leaf of a
subtree of this tree that has full depth $\ell$ and in which every nonleaf node
has $r/20$ children. The quadruple at a node depends only on the node and on the
child to which the path continues, and the $r/20$ quadruples at a node are
pairwise disjoint. For every selection in the
family, with $J_p$ the union of $\{e\}$ and its quadruples, the set $I\cup J_p$
has label $p$. Moreover, if $p$ is the label of a uniformly random leaf of
the subtree, then for every set $Z$ of $40$ points of $\Pi$,
\begin{equation}\label{eq:dispersion}
 \pr(Z\subseteq J_p)\le\ell^{40}(20/r)^{10}\le a^{-9}.
\end{equation}
The family depends only on the given data.
\end{lemma}
\begin{proof}
Build the subtree from the root downwards. At a node $\nu$ that is not full,
take quadruples greedily: choose a permitted point $j$ that leads to a node that is not full
(or a leaf), and by Lemma~\ref{lem:choice} with $E=I\cap R_\nu$ three further
permitted points $D$ with $\phi_\nu(E\cup\{j\}\cup D)=j$, all disjoint from the
earlier quadruples at $\nu$. The excluded points at $\nu$ are fewer than
$r/10$ selected at $\nu$, fewer than $r/10$ selected elsewhere
(Lemma~\ref{lem:potential}), at most $r/20$ hot points, at most $|I|+|F|\le300a$
points of $I\cup F$, fewer than $a/100$ points leading to full nodes, and at
most $r/5$ points in the at most $r/20$ earlier quadruples. So more than $r/3$
points remain. One of them serves as $j$, and the others form a set $U$ of
at least $r/4$ points, as required in Lemma~\ref{lem:choice}.

By Lemma~\ref{lem:queries} the quadruples on one path lie in pairwise disjoint
queries, which are disjoint from $R_0$. Hence $(I\cup J_p)\cap R_\nu=
(I\cap R_\nu)\cup Q_\nu$, where $Q_\nu$ is the quadruple of $\nu$, and
$(I\cup J_p)\cap R_0=(I\cap R_0)\cup\{e\}$. So the route of $I\cup J_p$ starts at
the root of the tree of $p$ and follows the path of $p$.

For~\eqref{eq:dispersion}, note that $Z\subseteq J_p$ means that every point of $Z$
lies in a quadruple of the path. Assign each point of $Z$ to the step at which this
happens, in at most $\ell^{40}$ ways. Since a quadruple has four points, at least
ten steps receive a point. At such a step, whatever the earlier steps were, the
given point lies in at most one of the $r/20$ disjoint quadruples at the current
node, so the quadruple of a uniformly random child contains it with probability at
most $20/r$. Hence each assignment occurs with probability at most $(20/r)^{10}$.
\end{proof}

\subsection{Marks}
\begin{lemma}\label{lem:smallcount}
For every $H\subseteq[d]$ with $|H|\le7a$, at most $a^{262+\zeta}$ labels satisfy
$|K_p\setminus H|\le40$.
\end{lemma}
\begin{proof}
Fix which at most $40$ of the $\ell$ steps are \emph{unrestricted}; at the other
steps the child index must lie in $H$. Let $b_t$ be the number of surviving
nodes at depth $t$, so $b_0\le a^{20}$. At an unrestricted step,
$b_{t+1}\le rb_t$. At a restricted step, $b_{t+1}\le M=\sum_\nu|R_\nu\cap H|$,
the sum over the surviving nodes. By the Cauchy--Schwarz inequality and
Lemma~\ref{lem:queries},
\[
 M^2\le|H|\sum_{z\in H}|\{\nu:z\in R_\nu\}|^2\le7a\,(M+\delta_0b_t^2),
\]
so $M\le7a+60\sqrt{(1+\zeta)a}\,b_t$. Put $c_\zeta=100\sqrt{1+\zeta}$. Then the upper bound $B_t$ defined by $B_0=a^{20}$,
$B_{t+1}=c_\zeta\sqrt aB_t$ at restricted and $B_{t+1}=rB_t$ at unrestricted steps
satisfies $b_t\le B_t$, because $7a\le40\sqrt a\,B_t$. Summing over the at most $(\ell+1)^{40}$ choices of
unrestricted steps gives at most $(\ell+1)^{40}a^{20}(c_\zeta\sqrt a)^{\ell}r^{40}=O(a^{260+\zeta})\le
a^{262+\zeta}$ labels.
\end{proof}

We now choose the marking at random. Independently for every label, the label
receives each of the $4a+1$ levels with probability $a^{-320-\zeta}$, and it stays
unmarked with the remaining probability. Every marked label receives an
independent uniform colour.

\begin{proposition}\label{prop:profiles}
There is a marking with the following properties.
\begin{enumerate}
\item[(M1)] $|P_H|<a$ for every $H\subseteq[d]$ with $|H|\le7a$.
\item[(M2)] Let an admissible past with at most $30a^2$ selections, a set
$I$ with $|I|<D_*$, a root position $e\notin I$ such that the root of the tree
$\psi((I\cap R_0)\cup\{e\})$ is not full, and a set $F_0$ with $|F_0|\le200a$ be given. Let $F_1=F_1(I)$ be the
union of all nonempty sets $K_g\setminus I$ of size at most $40$, over marked labels $g$.
Then $|F_1|\le40a$, and there is a profile for $I$ whose candidates belong to
the family of Lemma~\ref{lem:subtree} for the data $(\text{past},I,F_0\cup
F_1,e)$.
\end{enumerate}
\end{proposition}
\begin{proof}
\emph{(M1).} For fixed $H$, by Lemma~\ref{lem:smallcount} the expected number
of marked labels with $|K_p\setminus H|\le40$ is at most
$a^{262+\zeta}(4a+1)a^{-320-\zeta}\le a^{-56}$, so the probability that there are $a$ of
them is at most $\binom{a^{262+\zeta}}a(5a^{-319-\zeta})^a\le a^{-56a}$. This beats the
number of sets $H$, which is at most $d^{7a+1}$. So we may assume that for every
$H$ with $|H|\le7a$ fewer than $a$ marked labels satisfy $|K_p\setminus H|\le40$.
In particular $|P_H|<a$, and $|F_1(I)|\le40a$.

\emph{(M2).} Fix the data of (M2) and a set $F_1$ with $|F_1|\le40a$, and let
$\mathcal S$ be the family of Lemma~\ref{lem:subtree}; it does not depend on the
marking. Let $\lambda=|I|+s$. Expose the marks at levels below $\lambda$. Say
that a selection in $\mathcal S$ with label $p$ is \emph{spoiled} by a marked
label $g$ of level below $\lambda$ if $\emptyset\ne K_g\setminus I\subseteq
J_p$. If $p$ is not spoiled, then every active proper subset $S'$ of
$S_p=I\cup J_p$ has a label $g$ of level $|S'|<\lambda$ with $K_g\subseteq
S'\subseteq S_p$, so $K_g\setminus I\subseteq J_p$. Hence $K_g\subseteq I$ and
$g\in P_I$. So $\cP(S_p)\subseteq P_I$.

For a label $g$ let $\sigma_g$ be the fraction of leaves of the subtree that
are spoiled by $g$, and let $Y=\sum\sigma_g$ over marked $g$ of level below
$\lambda$ with $|K_g\setminus I|>40$. Each such $\sigma_g$ is at most
$\delta=a^{-9}$ by~\eqref{eq:dispersion}, since $K_g$ contains no root position.
The summands are independent. Averaging first over the leaf and using
Lemma~\ref{lem:smallcount} for $H=I\cup J_p$, which has fewer than $7a$ elements
and contains $K_g$ whenever $g$ spoils $p$, we get $\E Y\le a^{-56}$. By
Lemma~\ref{lem:prob}(a), $\pr(Y>1/2)\le\exp(-a^9/3)$.

Labels $g$ with $1\le|K_g\setminus I|\le40$ spoil nothing when $F_1=F_1(I)$,
because the quadruples avoid $F_1$. So, if $F_1=F_1(I)$ and $Y\le1/2$, then at least
half of the leaves are unspoiled. For the fixed set $F_1$, this last property is
determined by the exposed marks, and we now assume that it holds. No unspoiled label is
marked at a level below $\lambda$, because
$\emptyset\ne K_p\subseteq J_p$ and $K_p\cap I=\emptyset$, so that $p$ would spoil
itself. Given the exposed marks, each unspoiled label independently receives
level $\lambda$ with probability at least $a^{-320-\zeta}$. There are at least
$\frac12(r/20)^\ell$ unspoiled labels, so by Lemma~\ref{lem:prob}(b) at least $a^{40+\zeta}$
of them are marked at level $\lambda$, except with probability
$\exp(-\Omega(a^{80}))$. Their colours cover all of $[a^{10+\zeta}]$ except with
probability $a^{10+\zeta}(1-a^{-10-\zeta})^{a^{40+\zeta}}\le a^{10+\zeta}e^{-a^{30}}$.

A selection takes $O(\log a)$ bits to describe, so the data of (M2) together
with $F_1$ can be chosen in $2^{O(a^2\log a)}$ ways. A union bound over all of
them shows that with positive probability all events above hold
simultaneously. For the actual set $F_1(I)$ at least half of the leaves are unspoiled,
so we obtain unspoiled labels $p$
marked at level $\lambda=|I\cup J_p|$ whose colours cover $[a^{10+\zeta}]$. By
Lemma~\ref{lem:subtree} the sets $I\cup J_p$ are active with label $p$, so one such
label of each colour gives the profile.
\end{proof}

From now on we fix the forest, the weights, the choice functions and a marking
as in Proposition~\ref{prop:profiles}.

\paragraph{Designated profiles.} A \emph{datum} is a tuple
$(\text{past},I,e,F_0)$ as in (M2). For every datum we fix one profile for $I$ as
provided by (M2), and call it the \emph{designated profile} of the datum. A
past has at most $30a^2$ selections, each described by $O(\log a)$ bits, and
$I$ and $F_0$ have $O(a)$ elements, so there are at most $2^{O(a^2L)}$ data and
hence at most $2^{O(a^2L)}$ designated profiles. This matters in
Section~\ref{sec:density}, where we take a union bound over designated profiles:
the number of all profiles for a given $I$ can be as large as
$2^{\Omega(a^{10+\zeta}\log a)}$, which would be too many.

\section{Random data and the graph}\label{sec:graph}

\paragraph{Codes.} Let $w=(4a+s)\lceil\log(d+1)\rceil$. For $S\subseteq[d]$
with $|S|\le4a+s$ let $c(S)\in\F_2^w$ be the list of the elements of $S$ in
increasing order, each written in binary with $\lceil\log(d+1)\rceil$ bits,
padded with zeros. The map $c$ is injective. Put
\[
 Q_0=2^{d+uw}\beta^{u^2},\qquad R=Q_0^2,\qquad q=2^{5L},
 \qquad Q=RqQ_0 ,
\]
so that $\log Q=\Theta(a^2L)$ and $a^5\le q\le32a^5$.

\paragraph{Random data.} We choose the following at random.
\begin{enumerate}
\item \emph{Palettes.} For every row $i\in[d]$, letter $v\in[m]$ and column
$j\in[d]$, a palette $\Lambda(i,v,j)$: a sequence of $a^{20+2\zeta}$ independent uniform
symbols in $[\beta]$.
\item \emph{Tables.} For every $h\in[R]$, row $i$ and letter $v$: a uniform bit
$b^h(i,v)$, a uniform vector $e^h(i,v)\in\F_2^w$, and for every column $j$ a
symbol $X^h(i,v,j)$, drawn uniformly from the $a^{20+2\zeta}$ entries of the palette
$\Lambda(i,v,j)$. Given the palettes, all these choices are independent.
\item \emph{Indices and seeds.} For every word $x\in[m]^d$ and every colour
$\gamma\in[a^{10+\zeta}]$ a uniform pair $(h_\gamma(x),z_\gamma(x))\in[R]\times\F_q$,
the \emph{table index} and the \emph{seed} of $x$ for $\gamma$.
\end{enumerate}
The palettes for different $(i,v,j)$ are independent, and the pairs in (3) are
independent of each other and of the palettes and tables. Note that the palettes
and tables are the same for all colours; only the table index and the seed of a
word depend on the colour.

\paragraph{Valid words.} A word $x$ is \emph{valid} if for all distinct
$i,j\in[d]$ the palettes $\Lambda(i,x_i,j)$ and $\Lambda(j,x_j,i)$ have no common
symbol. Let $V$ be the set of valid words. For distinct $i,j$ these are two
independent palettes, so a fixed word is invalid with probability at most
$d^2a^{40+4\zeta}/\beta\le d^2a^{-20}=o(1)$. By Markov's inequality, with probability
$1-o(1)$ at most half of the words are invalid, that is, $|V|\ge m^d/2$.

\paragraph{Signatures.} Let $p$ be a marked label, $\gamma=\gamma(p)$, and let
$h=h_\gamma(x)$ be the table index of $x$. The \emph{ordinary image} of $x$
under $p$ consists of the bits $b^h(i,x_i)$ for all $i\in[d]$, the vectors
$e^h(i,x_i)$ for $i\in R_p$, and the matrix $M_p(x)=(X^h(i,x_i,j))_{i,j\in
R_p}$. It takes at most $Q_0$ values. The \emph{signature} $f_p(x)$ consists of
$(h_\gamma(x),z_\gamma(x))$ and the ordinary image; it takes at most $RqQ_0=Q$ values. For an active set $S$ we write $f_S=f_{p(S)}$ and $z_S(x)=z_{\gamma(p(S))}(x)$.

\paragraph{The involution.} For an active set $S$ with label $p$, let $\tau_S$
be the map on signatures that keeps $(h,z)$, flips the bit of every row outside
$S$, adds $c(S)$ to the vector of every row in $R_p\setminus S$, transposes the
principal submatrix of $M_p$ on $R_p\setminus S$, and changes nothing else. It is
an involution.

\paragraph{Hashes.} Encode the signatures of each label injectively by
polynomials $P_f$ of degree at most $a^3$ over $\F_q$, using the bits of a
description of $f$ as coefficients. This is possible for large $a$, since
$\log Q=O(a^2L)$. For active sets $B,D$ put
\[
 H_{B,D}(x)=P_{f_B(x)}(z_D(x)).
\]
This depends only on the labels of $B$ and $D$ and on $x$, and we use the same
notation for pairs of labels.

\begin{definition}[the graph]\label{def:graph}
Two distinct valid words $x,y$ are \emph{nonadjacent} if their agreement set
$S=S(x,y)$ is active, $f_S(y)=\tau_Sf_S(x)$, and
\begin{align}
 &f_B(x)=f_B(y)\ \text{ or }\ H_{B,S}(x)\ne H_{B,S}(y)
 &&\text{for every active }B\subsetneq S,\label{eq:test}\\
 &H_{B,D}(x)=H_{B,D}(y)&&\text{for all active }B\subsetneq D\subsetneq S.
 \label{eq:old}
\end{align}
Otherwise they are adjacent. This is symmetric, since $\tau_S$ is an
involution.
\end{definition}

\begin{remark}\label{rem:exact}
Let $x,y$ be valid words that agree on an active set $S$, have the same table
index for the colour of $p(S)$, and satisfy $f_S(y)=\tau_Sf_S(x)$. Then
$S(x,y)=S$: for every row $i\notin S$ the bits of $x$ and $y$ differ, which is
impossible if $x_i=y_i$.
\end{remark}

\section{Independent triples and rotations}\label{sec:rotation}

\begin{lemma}\label{lem:triple}
In every independent set $\{x,y,z\}$ of size three, two of the agreement
sets are equal and strictly contained in the third.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:sunflower} the three agreement sets form a sunflower with
core $C$. All three are active, so they have labels and sizes at most $4a+s$.

\emph{Step 1: two petals in one region are impossible.} Suppose that $i$ is a
private coordinate of $S(x,y)$, $j$ a private coordinate of $S(x,z)$, and
$i,j\in R_p$ for the label $p$ of $S(y,z)$. Then $i\ne j$ and $i,j\notin
S(y,z)$. Since $\tau_{S(y,z)}$ transposes the matrix on $R_p\setminus
S(y,z)$, the entry $(i,j)$ of $M_p(y)$ equals the entry $(j,i)$ of $M_p(z)$. The
first is a symbol of the palette $\Lambda(i,y_i,j)=\Lambda(i,x_i,j)$ and the second
a symbol of the palette $\Lambda(j,z_j,i)=\Lambda(j,x_j,i)$. So these two palettes
have a common symbol, contradicting the validity of $x$. The table used by $x$
plays no role here. The same argument applies to every choice of two
petals and the region of the third set.

\emph{Step 2: equal labels.} Suppose all three agreement sets have the same
label $p$. Nonadjacency preserves the table index, so all three words use the
same table for $\gamma(p)$. Choose a row $t$ outside the three sets; it exists
since $3(4a+s)<d$. For each of the three pairs, the bits of row $t$ of the two
words are different, which is impossible for three bits.

\emph{Step 3: the routes.} Otherwise consider $R_0$ as a common root, whose
children are the trees, and the first node at which the three routes do not all
continue together. Its query lies in all three regions. It meets some petal,
since otherwise the three sets meet it in the same set. By Step~1 it meets
exactly one petal, say that of $S(x,y)$ at $i$. Then $S(x,z)$ and $S(y,z)$ meet
the query in the same set and continue together. If they separate later, the
query at that node meets the petal of one of them, say $S(x,z)$, at $j$; then
$i,j$ both lie in the region of $S(y,z)$, contradicting Step~1. The other case
is symmetric. So $S(x,z)$ and $S(y,z)$ have a common label $p$, and $i\in R_p$.
Since $i\notin S(x,z)\cup S(y,z)$, the vector of row $i$ at $z$ is obtained
from that at $x$ by adding $c(S(x,z))$, and from that at $y$ by adding
$c(S(y,z))$. The words $x$ and $y$ use the table of $z$ for $\gamma(p)$ and
have $x_i=y_i$, so these vectors at $x$ and $y$ coincide. Hence
$c(S(x,z))=c(S(y,z))$ and, by injectivity, $S(x,z)=S(y,z)$. Both sets are
equal to their intersection $C$, while $S(x,y)\supseteq C\cup\{i\}$.
\end{proof}

In an independent triple we call the pair with the larger agreement set the
\emph{close pair}, the third word the \emph{outgroup}, and the smaller
agreement set the \emph{base}.

\begin{lemma}\label{lem:propagate}
Let $\{u,v,w\}$ be an independent triple with close pair $u,v$, outgroup $w$
and base $D$. Then $f_D(u)=f_D(v)$. Moreover, for every active $B\subsetneq D$,
if $f_B(w)=f_B(u)$ then $f_B(w)=f_B(v)$.
\end{lemma}
\begin{proof}
We have $f_D(w)=\tau_Df_D(u)$ and $f_D(w)=\tau_Df_D(v)$, so $f_D(u)=f_D(v)$. Let
$B\subsetneq D$ be active with $f_B(w)=f_B(u)$. Since $f_D(w)=\tau_Df_D(u)$, we have
$z_D(w)=z_D(u)$, and hence $H_{B,D}(w)=H_{B,D}(u)$. By~\eqref{eq:old} for
$uv$, whose agreement set strictly contains $D$, $H_{B,D}(u)=H_{B,D}(v)$. So
$H_{B,D}(w)=H_{B,D}(v)$, and~\eqref{eq:test} for $wv$, whose agreement set is $D$,
gives $f_B(w)=f_B(v)$.
\end{proof}

\begin{lemma}\label{lem:norotation}
The graph on $V$ is rotation-free, and $\alpha\le2^{4a+1}$.
\end{lemma}
\begin{proof}
\emph{Slides preserve the close pair.} Suppose that the token on $y$ slides to
$y'$, while tokens stay on $x$ and $z$, and put $D=S(x,z)$. We claim that the
close pair, viewed as a pair of tokens, is the same in $\{x,y,z\}$ and
$\{x,y',z\}$. Up to exchanging $x$ and $z$, and reversing the slide, there are
two ways in which it could change.

\emph{Case 1: $\{x,y\}$ is the close pair before and $\{y',z\}$ after.} Then $z$
is the outgroup before and $x$ after, so both triples have base $D$, and
$S(y,z)=S(x,y')=D$, while $D\subsetneq S(x,y)$ and $D\subsetneq S(z,y')$. By Lemma~\ref{lem:propagate}, $f_D(y)=f_D(x)$ and
$f_D(y')=f_D(z)=\tau_Df_D(x)=\tau_Df_D(y)$. All four words agree on $D$ and use
the same table for the colour of $p(D)$, so $S(y,y')=D$ by
Remark~\ref{rem:exact}. We check~\eqref{eq:test} and~\eqref{eq:old} for $yy'$.
Let $B\subsetneq D$ be active. If $f_B(x)=f_B(z)$, then
Lemma~\ref{lem:propagate} in both triples gives $f_B(y)=f_B(z)=f_B(x)=f_B(y')$.
Otherwise $H_{B,D}(x)\ne H_{B,D}(z)$ by~\eqref{eq:test} for $xz$, and
\eqref{eq:old} for the close pairs $xy$ and $zy'$ gives $H_{B,D}(y)\ne
H_{B,D}(y')$. For active $B\subsetneq D'\subsetneq D$, \eqref{eq:old} for $xz$,
$xy$ and $zy'$ gives $H_{B,D'}(y)=H_{B,D'}(x)=H_{B,D'}(z)=H_{B,D'}(y')$. So $yy'$
is a nonedge, contradicting the slide, which moves the token along the edge $yy'$.

\emph{Case 2: $\{x,z\}$ is the close pair before and $\{x,y'\}$ after.} Let $A$
be the base before, so $S(x,y)=S(y,z)=A\subsetneq D$. The base after is
$D=S(z,x)=S(z,y')$, and $D\subsetneq S(x,y')$. By Lemma~\ref{lem:propagate} before, $f_A(x)=f_A(z)$, and
applied after with $B=A$, $f_A(y')=f_A(x)$. Hence
$f_A(y')=f_A(x)=\tau_Af_A(y)$. Since $y$ and $y'$ agree on $A$ and use the
same table for the colour of $p(A)$, Remark~\ref{rem:exact} gives $S(y,y')=A$. Let $B\subsetneq A$ be active. If $f_B(y)=f_B(x)$,
then Lemma~\ref{lem:propagate} before gives $f_B(y)=f_B(z)$, so
$f_B(z)=f_B(x)$, and after gives $f_B(y')=f_B(z)=f_B(y)$. Otherwise
$H_{B,A}(y)\ne H_{B,A}(x)$ by~\eqref{eq:test} for $xy$, and \eqref{eq:old} for $xy'$ gives
$H_{B,A}(x)=H_{B,A}(y')$, so $H_{B,A}(y)\ne H_{B,A}(y')$. For active
$B\subsetneq A'\subsetneq A$, \eqref{eq:old} for $yx$ and $xy'$ gives
$H_{B,A'}(y)=H_{B,A'}(x)=H_{B,A'}(y')$. Again $yy'$ is a nonedge, a contradiction.

\emph{No rotation.} By the claim, the close pair of tokens never changes. In a
rotation the tokens return to the same three vertices permuted cyclically, so
the pair of tokens on the vertices of the close pair would change.

\emph{Independence number.} Let $Y$ be an independent set with at least three
elements, and let $D=S(u,v)$ be an agreement set of minimum size among pairs in
$Y$. For every other word $x\in Y$, Lemma~\ref{lem:triple} for $\{u,v,x\}$ shows that
$D$ is one of the two equal sets, so $x$ agrees with $u$ and $v$ on $D$. Hence all
agreement sets of pairs in $Y$ contain $D$. The relation ``$S(x,y)\supsetneq D$ or
$x=y$'' is an equivalence relation on $Y$: if $S(x,y)$ and $S(y,z)$ strictly contain
$D$, then so does $S(x,z)$, since otherwise $S(x,z)=D$ would be strictly contained in
both other sets, which Lemma~\ref{lem:triple} excludes. The relation has at most two classes, since
three representatives would have three equal agreement sets, contradicting
Lemma~\ref{lem:triple}. Within a class all agreement sets have size larger than
$|D|$. Agreement sets of pairs in $Y$ are active, so they have at most $4a+1$
different sizes. By induction on the number $t$ of sizes that occur, $|Y|\le2^t$. So
$|Y|\le2^{4a+1}$.
\end{proof}

\section{Uniformity of projections}\label{sec:uniform}

Fix a marked label $p$. For a set $D\subseteq[d]$ of rows and a table $h$, the
\emph{ordinary projection} $F_{h,D}(v)$ of $v\in[m]^D$ consists, for every
$i\in D$, of the bit $b^h(i,v_i)$ and, if $i\in R_p$, of the vector $e^h(i,v_i)$
and the symbols $X^h(i,v_i,j)$, $j\in R_p$. Let $Y_D$ be the set of all
formal values, that is, the product over $i\in D$ of the row alphabets, which are
$\{0,1\}\times\F_2^w\times[\beta]^{R_p}$ for $i\in R_p$ and $\{0,1\}$ for $i\notin R_p$.
Then $|Y_D|\le Q_0$. Put
\[
 H=2^{1+w}\beta^u ,\qquad b=\lceil600\log H\rceil .
\]
Then $H$ is the size of the largest row alphabet, $\log H=\Theta(aL)$ and
$b=\Theta(aL)$. A probability distribution $\mu$ on $[m]^D$ is \emph{spread} if
$\mu_J(v)\le2^{-b|J|}$ for every nonempty $J\subseteq D$ and every $v\in[m]^J$,
where $\mu_J$ is the marginal on $J$.

\begin{lemma}\label{lem:uniform}
With probability $1-o(1)$ over the palettes and tables, for every marked label,
every $D\subseteq[d]$ and every spread distribution $\mu$ on $[m]^D$,
\[
 \frac1R\sum_{h=1}^R\big\|(F_{h,D})_*\mu-\Unif(Y_D)\big\|_{\TV}<0.01 ,
\]
where $\|\cdot\|_{\TV}$ is half the $\ell_1$ distance.
\end{lemma}

The proof has five steps. Steps~1 and~2 show that for most palettes the output of a
random letter in one row, over a random table, is nearly uniform when tested against
any function, up to a few exceptional letters. Steps~3 and~4 treat a single random
table: we bound a moment of the output density of one row and then of all rows, by
induction. Step~5 passes to the $R$ fixed tables.

\paragraph{Conventions.} For a finite set $\mathcal Z$ and a function $g$ on
$\mathcal Z$ we write $\E_{y\in\mathcal Z}\,g(y)$ for the average of $g$ over
$\mathcal Z$. Densities on $\mathcal Z$ are with respect to the uniform
distribution. Put
\[
 \theta=\frac{60}{59},\qquad\eps=a^{-4},\qquad \kappa=a^{10+\zeta} .
\]
Then $\frac1{60}+\frac1\theta=1$ and $60(\theta-1)=\theta$. Let
$\mathcal Y=\{0,1\}\times\F_2^w\times[\beta]^{R_p}$, so $|\mathcal Y|=H$. For a table
$h$, a row $i$ and a letter $v$ let
\[
 g^h_i(v)=\big(b^h(i,v),\,e^h(i,v),\,(X^h(i,v,j))_{j\in R_p}\big)\in\mathcal Y
\]
be the \emph{output} of $v$. Given the palettes, the outputs $g^h_i(v)$ of a random
table are independent for different pairs $(i,v)$. We write $K_{i,v}$ for the
distribution of $g^h_i(v)$ given the palettes and $K_{i,v}g$ for the mean of a
function $g$ under $K_{i,v}$: the bit and the vector are uniform, and the symbol in
column $j$ is a uniform entry of $\Lambda(i,v,j)$, independently for all $j$.

\begin{proof}[Proof of Lemma~\ref{lem:uniform}]
\emph{Step 1: one letter.} Fix a row $i$ and a letter $v$. We show that for every
function $g\ge0$ on $\mathcal Y$, over the random palettes,
\begin{equation}\label{eq:letter}
 \E\,(K_{i,v}g)^{60\kappa}\le\big(\xi^{60u}\,\E_{y\in\mathcal Y}\,g(y)^{60}\big)^\kappa,
 \qquad\xi=1+60a^{-9} .
\end{equation}

\emph{(1a) Sampling.} Let $X_1,\dots,X_T$ be independent and uniform in $[\beta]$,
let $G$ be a function on $[\beta]$ with $0\le G\le M$ and mean $\bar G$, and put
$\Sigma=\sum_lG(X_l)$. Then for all integers $k\ge0$ and reals $c\ge0$,
\[
 \E(\Sigma+c)^k\le(T\bar G+c+kM)^k .
\]
This is clear for $k=0$. For the step from $k$ to $k+1$ write
\[
 \E(\Sigma+c)^{k+1}=c\,\E(\Sigma+c)^k+\sum_l\E\big[G(X_l)(\Sigma+c)^k\big].
\]
In the $l$-th term $\Sigma\le\Sigma_l+M$, where $\Sigma_l=\Sigma-G(X_l)$ is
independent of $X_l$. So this term is at most
$\bar G\,\E(\Sigma_l+M+c)^k\le\bar G\,\E(\Sigma+M+c)^k$. By induction, applied with
$c+M$ in place of $c$, we get
\[
 \E(\Sigma+c)^{k+1}\le(T\bar G+c)\,\E(\Sigma+c+M)^k\le(T\bar G+c)
 \big(T\bar G+c+(k+1)M\big)^k ,
\]
which proves the claim.

\emph{(1b) One palette.} Let $G\ge0$ be a function on $[\beta]$, and let
$\nu\ge0$ satisfy $\nu^{60}=\E_{y\in[\beta]}G(y)^{60}$. Then $\bar G\le\nu$ and
$G\le\beta^{1/60}\nu=a^{1+\zeta}\nu$. So (1a) with $T=a^{20+2\zeta}$, $M=a^{1+\zeta}\nu$, $c=0$ and
$k=60\kappa$ shows that the mean of $G$ over the entries of a random palette satisfies
\[
 \E\Big(\frac\Sigma T\Big)^{60\kappa}\le\Big(\nu+\frac{60\kappa\cdot a^{1+\zeta}\nu}{a^{20+2\zeta}}\Big)^{60\kappa}
 =(\xi\nu)^{60\kappa}=\xi^{60\kappa}\big(\E_{y\in[\beta]}\,G(y)^{60}\big)^\kappa .
\]

\emph{(1c) All palettes of the row.} We may average $g$ over the bit and the vector
first: this does not change $K_{i,v}g$, and by Jensen's inequality it does not
increase $\E_{\mathcal Y}g^{60}$. So let $g$ be a function on $[\beta]^{R_p}$. For
$C\subseteq R_p$ and $X\in[\beta]^{R_p}$ let $A_Cg(X)$ be the mean of $g$ when the
coordinates $j\in C$ of $X$ are replaced by independent uniform entries of the
palettes $\Lambda(i,v,j)$. We claim that for every $C$ there is a function $U_C\ge0$
on $[\beta]^{R_p}$, not depending on the palettes, with
\[
 \E\big(A_Cg(X)\big)^{60\kappa}\le U_C(X)^\kappa\ \text{ for all }X,\qquad
 \E_X\,U_C(X)\le\xi^{60|C|}\,\E_X\,g(X)^{60} .
\]
For $C=\emptyset$ take $U_\emptyset=g^{60}$. Suppose that the claim holds for $C$,
and let $j\in R_p\setminus C$. Write $X^{j\to y}$ for $X$ with coordinate $j$
replaced by $y$. Then $A_{C\cup\{j\}}g(X)$ is the mean of $A_Cg(X^{j\to y})$ over the
entries $y$ of $\Lambda(i,v,j)$, and $A_Cg$ does not depend on this palette. Fix
the palettes of the columns in $C$ and apply (1b) to the palette $\Lambda(i,v,j)$;
then average over the palettes of the columns in $C$. This gives
\[
 \E\big(A_{C\cup\{j\}}g(X)\big)^{60\kappa}\le\xi^{60\kappa}\,
 \E\Big(\E_{y\in[\beta]}\,A_Cg(X^{j\to y})^{60}\Big)^\kappa\le\xi^{60\kappa}
 \Big(\E_{y\in[\beta]}\,U_C(X^{j\to y})\Big)^\kappa ,
\]
where the last step is Minkowski's inequality for the $L^\kappa$ norm over the palettes. So
$U_{C\cup\{j\}}(X)=\xi^{60}\,\E_yU_C(X^{j\to y})$ has the required properties. For
$C=R_p$ the function $A_Cg$ is constant with value $K_{i,v}g$. Choosing $X$ with
$U_{R_p}(X)\le\E_XU_{R_p}(X)$ and using $|R_p|=u$ we obtain~\eqref{eq:letter}.

\emph{(1d) Conclusion.} Suppose that $\E_{\mathcal Y}g^{60}\le(1+\eps/8)^{60}$. Since
$u=O(a)$, we have $\xi^u\le e^{60ua^{-9}}\le e^{\eps/8}$ for large $a$, and
$1+\eps\ge e^{3\eps/4}$. By~\eqref{eq:letter} and Markov's inequality,
\begin{equation}\label{eq:badletter}
 \pr\big(K_{i,v}g>1+\eps\big)\le\Big(\frac{\xi^u(1+\eps/8)}{1+\eps}\Big)^{60\kappa}\le
 e^{-60\kappa\eps/2}=e^{-30a^{6+\zeta}} .
\end{equation}

\emph{Step 2: all letters together.} We show that with probability $1-o(1)$ over the
palettes the following holds for every marked label $p$ and every row $i$: for every
$\nu\ge0$ and every function $g\ge0$ on $\mathcal Y$ with $\E_{\mathcal
Y}g^{60}\le\nu^{60}$,
\begin{equation}\label{eq:fewbad}
 K_{i,v}g\le(1+\eps)\nu\quad\text{for all but at most $H$ letters }v .
\end{equation}
The exceptional letters may depend on $g$. If $\nu=0$, then $g=0$. Otherwise we may
scale so that $\nu=1$. Then $g\le H^{1/60}\le H$. Round all values of $g$ up to integer
multiples of $\eps/8=1/(8a^4)$. The resulting function $g'$ satisfies $g\le
g'\le g+\eps/8$, so $\E_{\mathcal Y}g'^{60}\le(1+\eps/8)^{60}$ by Minkowski's
inequality, and it is one of at most $(8a^4H+1)^H$ functions. If~\eqref{eq:fewbad}
fails for $g$, then $K_{i,v}g'>1+\eps$ for at least $H+1$ letters $v$. The palettes of
different letters are independent. So by~\eqref{eq:badletter} this happens for
some $p$, $i$ and $g'$ with probability at most
\[
 a^{421+2\zeta}\,d\,(8a^4H+1)^H\,m^{H+1}e^{-30a^{6+\zeta}(H+1)}=o(1),
\]
since $\log m\le a^{5+\zeta}$ and $\log H=O(aL)$. From now on we fix palettes with this
property.

We derive an inequality for weighted letters. Let $k_v$ be the density of
$K_{i,v}$, let $w_v\ge0$ for $v\in[m]$, and put $\omega=\sum_vw_v$. Then
\begin{equation}\label{eq:kernel}
 \E_{y\in\mathcal Y}\Big(\sum_vw_vk_v(y)\Big)^\theta\le(1+2\eps)^2\,\omega^\theta+
 H^4\sum_vw_v^\theta .
\end{equation}
To see this, put $k=\sum_vw_vk_v$ and $N_*=\E_{\mathcal Y}k^\theta$. We may assume
$N_*>0$. Let $g=k^{\theta-1}$ and $\nu=N_*^{1/60}$. Since $60(\theta-1)=\theta$, we have
$\E_{\mathcal Y}g^{60}=N_*=\nu^{60}$, and therefore $g\le H^{1/60}\nu\le H\nu$. Let $E$
be the set of the at most $H$ exceptional letters in~\eqref{eq:fewbad}, and put
$\omega_E=\sum_{v\in E}w_v$. Then
\[
 N_*=\E_{y\in\mathcal Y}\,k(y)g(y)=\sum_vw_v\,K_{i,v}g\le(1+\eps)\nu\omega+H\nu\omega_E .
\]
Dividing by $\nu$ and using $1-\frac1{60}=\frac1\theta$ we get
$N_*^{1/\theta}\le(1+\eps)\omega+H\omega_E$. If $H\omega_E\le\eps\omega$, then
$N_*\le(1+2\eps)^\theta\omega^\theta\le(1+2\eps)^2\omega^\theta$. Otherwise
$\omega<H\omega_E/\eps$, so $N_*^{1/\theta}\le3H\omega_E/\eps$. By the power mean
inequality $\omega_E^\theta\le H^{\theta-1}\sum_{v\in E}w_v^\theta\le
H\sum_vw_v^\theta$, so
\[
 N_*\le\Big(\frac{3H}\eps\Big)^2\omega_E^\theta\le9a^8H^3\sum_vw_v^\theta\le
 H^4\sum_vw_v^\theta .
\]
This proves~\eqref{eq:kernel}.

\emph{Step 3: one row of a random table.} We first note that independent nonnegative
random variables $X_1,\dots,X_t$ satisfy
\begin{equation}\label{eq:rosenthal}
 \E\Big(\sum_vX_v\Big)^\theta\le\Big(\sum_v\E X_v\Big)^\theta+\sum_v\E X_v^\theta .
\end{equation}
Indeed, put $\Sigma=\sum_vX_v$ and $\Sigma_v=\Sigma-X_v$. Since $0<\theta-1\le1$, the
function $x\mapsto x^{\theta-1}$ is subadditive and concave on $[0,\infty)$. Hence
$\Sigma^\theta=\sum_vX_v\Sigma^{\theta-1}\le\sum_v(X_v^\theta+X_v\Sigma_v^{\theta-1})$,
and by independence and Jensen's inequality
$\E[X_v\Sigma_v^{\theta-1}]\le\E X_v\cdot(\E\Sigma)^{\theta-1}$. Summing over $v$
gives~\eqref{eq:rosenthal}.

Now let $w_v\ge0$ for $v\in[m]$. The point mass at $g_i^h(v)$ has density
$H\cdot\mathbf 1[g_i^h(v)=y]$ at $y\in\mathcal Y$. We claim that for a random table
$h$,
\begin{equation}\label{eq:row}
 \E_h\,\E_{y\in\mathcal Y}\Big(\sum_vw_v\,H\,\mathbf 1[g^h_i(v)=y]\Big)^\theta\le
 (1+5\eps)\Big(\sum_vw_v\Big)^\theta+H^5\sum_vw_v^\theta .
\end{equation}
For fixed $y$ apply~\eqref{eq:rosenthal} to the independent variables
$X_v=w_vH\,\mathbf 1[g^h_i(v)=y]$, which have expectation $w_vk_v(y)$. The average over $y$
of the first term on the right is bounded by~\eqref{eq:kernel}. The average over $y$ of
$\E X_v^\theta$ is $w_v^\theta H^{\theta-1}\le Hw_v^\theta$. Since
$(1+2\eps)^2\le1+5\eps$ and $H^4+H\le H^5$, this proves~\eqref{eq:row}.

\emph{Step 4: a single random table.} Let $D\subseteq[d]$, let $\mu$ be a spread
distribution on $[m]^D$, and let
\[
 f_h(y)=\sum_{v\in[m]^D}\mu(v)\prod_{i\in D}H\,\mathbf 1[g^h_i(v_i)=y_i],\qquad
 y\in\mathcal Y^D ,
\]
be the density of the outputs of all rows in $D$ under $\mu$. We claim that for a random
table
\begin{equation}\label{eq:allrows}
 \E_h\,\E_{y\in\mathcal Y^D}\,f_h(y)^\theta\le
 \big(1+5\eps+H^5\rho\big)^{|D|},\qquad\rho=2^{-b(\theta-1)} .
\end{equation}
For disjoint $S,J\subseteq D$ and $z\in[m]^J$ put
\[
 f_{S,z}(y)=\sum_{v:\,v_J=z}\mu(v)\prod_{i\in S}H\,\mathbf 1[g^h_i(v_i)=y_i],\qquad
 \Psi(S,J)=\sum_{z\in[m]^J}\E_h\,\E_y\,f_{S,z}(y)^\theta .
\]
Let $i\in D\setminus(S\cup J)$. For $z\in[m]^J$ and a letter $c$ let $(z,c)\in[m]^{J\cup\{i\}}$
be the extension of $z$ with $c$ in row $i$. Then
\[
 f_{S\cup\{i\},z}(y)=\sum_{c\in[m]}f_{S,(z,c)}(y)\,H\,\mathbf 1[g^h_i(c)=y_i],\qquad
 \sum_{c\in[m]}f_{S,(z,c)}=f_{S,z},
\]
and the functions $f_{S,(z,c)}$ depend neither on row $i$ of the table nor on $y_i$.
So we can fix all other rows of the table and all other coordinates of $y$ and
apply~\eqref{eq:row} with weights $f_{S,(z,c)}(y)$. Averaging and summing over
$z$ gives
\[
 \Psi(S\cup\{i\},J)\le(1+5\eps)\,\Psi(S,J)+H^5\,\Psi(S,J\cup\{i\}) .
\]
Moreover, since $\mu$ is spread,
$\Psi(\emptyset,J)=\sum_z\mu_J(z)^\theta\le2^{-b|J|(\theta-1)}=\rho^{|J|}$. By induction
on $|S|$ we obtain
\[
 \Psi(S,J)\le(1+5\eps+H^5\rho)^{|S|}\rho^{|J|} ,
\]
and $S=D$, $J=\emptyset$ is~\eqref{eq:allrows}. By the choice of $b$ we have
$\rho\le H^{-600/59}\le H^{-10}$, so $H^5\rho\le\eps$. As $d=O(a^2)$, the right-hand side
of~\eqref{eq:allrows} is at most $e^{6\eps d}=1+O(a^{-2})$.

It remains to pass from moments to total variation. Let $\delta=1/2000$ and
$\varphi(x)=x^\theta-1-\theta(x-1)$ for $x\ge0$. This function is convex and nonnegative,
with $\varphi(1)=0$. Put $\sigma=\varphi'(1+\delta)=\theta((1+\delta)^{\theta-1}-1)>0$,
an absolute constant. Then for all $x\ge0$
\begin{equation}\label{eq:tangent}
 |x-1|\le2\delta+(1-x)+\frac2\sigma\,\varphi(x) .
\end{equation}
This is clear for $x\le1$, and also for $1\le x\le1+\delta$, where
$|x-1|-(1-x)=2(x-1)\le2\delta$. For $x\ge1+\delta$ the tangent at $1+\delta$ gives
$\varphi(x)\ge\sigma(x-1-\delta)$, which is~\eqref{eq:tangent}. Now $\E_yf_h(y)=1$
for every $h$. Applying~\eqref{eq:tangent} to $x=f_h(y)$ and averaging over $y$ and
$h$ we get
\[
 \E_h\,\tfrac12\,\E_y\,|f_h(y)-1|\le\delta+\frac1\sigma\Big(\E_h\,\E_yf_h(y)^\theta-1\Big)
 =\delta+O(a^{-2})\le0.001 .
\]
The left-hand side is the expected total variation distance between the distribution
of the outputs of all rows and $\Unif(\mathcal Y^D)$. The projection $F_{h,D}$ is
obtained from the outputs by deleting the vectors and symbols of the rows outside $R_p$.
This maps $\Unif(\mathcal Y^D)$ to $\Unif(Y_D)$ and does not increase total variation
distances. So for every marked label, every $D$ and every spread $\mu$ on $[m]^D$,
\begin{equation}\label{eq:fresh}
 \E_h\big\|(F_{h,D})_*\mu-\Unif(Y_D)\big\|_{\TV}\le0.001\qquad\text{for a random table $h$.}
\end{equation}

\emph{Step 5: the actual tables.} Let $T=10^6Q_0$. For a \emph{sample}
$\mathbf s=(s_1,\dots,s_T)$ of elements of $[m]^D$ let $\mu_{\mathbf s}$ be the uniform
distribution on its entries. Let $\mu$ be any distribution on $[m]^D$, and let the
entries of $\mathbf s$ be independent with distribution $\mu$. For a fixed map $F:[m]^D\to
Y_D$ and $y\in Y_D$ let $\pi(y)$ be the mass of $y$ under $F_*\mu$. Its mass under
$F_*\mu_{\mathbf s}$ has mean $\pi(y)$ and variance at most $\pi(y)/T$. By the
Cauchy--Schwarz inequality,
\[
 \E_{\mathbf s}\big\|F_*\mu-F_*\mu_{\mathbf s}\big\|_{\TV}\le\frac12\sum_{y\in
 Y_D}\sqrt{\frac{\pi(y)}T}\le\frac12\sqrt{\frac{|Y_D|}T}\le\frac1{2000} .
\]
We use this for the $R$ given tables and for a fresh random table $h'$. It follows
that some sample $\mathbf s$ satisfies
\[
 \frac1R\sum_{h=1}^R\big\|(F_{h,D})_*\mu-(F_{h,D})_*\mu_{\mathbf s}\big\|_{\TV}+
 \E_{h'}\big\|(F_{h',D})_*\mu-(F_{h',D})_*\mu_{\mathbf s}\big\|_{\TV}\le0.001 .
\]
Suppose now that the lemma fails for a label, a set $D$ and a spread distribution
$\mu$. By~\eqref{eq:fresh} and the triangle inequality there is a sample $\mathbf s$
with
\begin{align}
 \E_{h'}\big\|(F_{h',D})_*\mu_{\mathbf s}-\Unif(Y_D)\big\|_{\TV}&\le0.002,
 \label{eq:samplefresh}\\
 \frac1R\sum_{h=1}^R\big\|(F_{h,D})_*\mu_{\mathbf s}-\Unif(Y_D)\big\|_{\TV}&\ge0.009 .
 \label{eq:samplefixed}
\end{align}
The sample need not be spread, but this is not needed. Property~\eqref{eq:samplefresh}
does not depend on the $R$ tables. For a fixed label, $D$ and sample
with~\eqref{eq:samplefresh}, the $R$ summands in~\eqref{eq:samplefixed} are independent,
lie in $[0,1]$ and have expectation at most $0.002$. By Lemma~\ref{lem:prob}(a) with
$\delta=1$, \eqref{eq:samplefixed} has probability at most
$e^{(e-1)0.002R-0.009R}\le e^{-R/200}$. There are at most
\[
 a^{421+2\zeta}\,2^d\,m^{dT}=e^{O(a^{7+\zeta}\cdot Q_0)}
\]
choices of the label, $D$ and the sample, since $\log m\le a^{5+\zeta}$, and $R=Q_0^2$. So with
probability $1-o(1)$ no such sample exists.
\end{proof}

\section{Lists and block prediction}\label{sec:blocks}

Fix $I$ with $|I|<D_*$ and a profile for $I$. The \emph{history} of a word $x$
on $P_I$ is the family of all hash values $P_{f_g(x)}(z_{g'}(x))$ for ordered
pairs of labels $g,g'\in P_I$ (with $f_g$ and $z_{g'}$ defined for labels as for
sets). By (M1) it takes at most $q^{a^2}$ values. A \emph{class} is a set of
valid words with given letters on $I$ and a given history; let $W'$ be any subset
of a class. For a candidate $p$, the words of $W'$ with given letters on $J_p$
form a \emph{group}. Put $S=I\cup J_p$, $D=[d]\setminus S$ and $\gamma=\gamma(p)$.

\paragraph{Free images and compatibility.} The \emph{free image} of a word
$x$ in a group is $(h,z,y)$, where $(h,z)=(h_\gamma(x),z_\gamma(x))$ and $y$ is
the part of the ordinary image of $x$ under $p$ coming from the rows in $D$.
The rows in $S$ have the same letters in the whole group. Let $\tau$ be the map
on the set $Y_D$ of formal values of $y$ that flips the bits, adds $c(S)$ to the vectors
and transposes the matrix entries in $(R_p\setminus S)^2$; it is a fixed-point-free
involution, since $D\ne\emptyset$. Let $U$ be the set of formal tuples of
signatures of all labels in $P_I$; by (M1) $|U|\le Q^a$. The \emph{tuple} of a word
consists of its signatures for the labels in $P_I$. For a seed $z\in\F_q$, call
$u_0,u_1\in U$ \emph{compatible at $z$} if for every $g\in P_I$, either the
signatures of $g$ in $u_0$ and $u_1$ are equal or $P_{u_0(g)}(z)\ne P_{u_1(g)}(z)$.
This relation is symmetric. Two distinct polynomials of degree at most $a^3$ agree in
at most $a^3$ points, so any two tuples are incompatible at at most $a^4$ of the $q$
seeds.

\begin{lemma}\label{lem:pairing}
Two words of a group with free images $(h,z,y)$ and $(h,z,\tau y)$ and with
tuples that are compatible at $z$ are nonadjacent.
\end{lemma}
\begin{proof}
Let $x$ and $x'$ be the words. Their rows in $S$ have equal letters and use the same
table, so the parts of their ordinary images from these rows coincide, and
$f_S(x')=\tau_Sf_S(x)$. By Remark~\ref{rem:exact} their agreement set is $S$, which is
active. If $B\subsetneq S$ is active, then $p(B)\in\cP(S)\subseteq P_I$. So
condition~\eqref{eq:test} follows from compatibility at $z=z_S(x)=z_S(x')$, and
condition~\eqref{eq:old} follows from the equal histories.
\end{proof}

\begin{lemma}\label{lem:orient}
In every group one can choose $O(Q\log(2|U|))$ \emph{representatives} and
lists $L(u)$ of free images for $u\in U$, described jointly by
$O(Q\log^2(2|U|))$ bits given the compatibility relations, such that every word
of the group with no nonedge to a representative has its free image in
$L(u)$, where $u$ is its tuple. Moreover, for every
$h$ and every orbit $\{y_0,y_1\}$ of $\tau$ there is a side $i\in\{0,1\}$, the
\emph{restricted side}, such that for every $u\in U$
\[
 \big|\{z\in\F_q:(h,z,y_i)\in L(u)\}\big|\le0.8\,q .
\]
\end{lemma}
\begin{proof}
Work separately for each $h$ and each orbit $\{y_0,y_1\}$, where the elements of each
orbit are ordered by a fixed rule. At the beginning every
$L(u)$ contains all $(h,z,y_0)$ and $(h,z,y_1)$. We delete elements in
$t_0=\lceil3\log(2|U|)\rceil$ rounds. At any time let $X_i$, for $i\in\{0,1\}$, be the
set of all $u\in U$ such that $(h,z,y_i)$ has been deleted from $L(u)$ for fewer than
$q/5$ seeds $z$. These sets can only shrink.

In one round we do the following for every seed $z$, where $X_1$ is the set at the
beginning of the round.
\begin{enumerate}
\item[(i)] If the group contains a word with free image $(h,z,y_0)$ whose tuple
$u_0$ is compatible at $z$ with at least $\frac9{10}|X_1|$ elements of $X_1$, choose one
such word as a representative, and delete $(h,z,y_1)$ from $L(u)$ for all $u\in U$ that are
compatible with $u_0$ at $z$.
\item[(ii)] Otherwise delete $(h,z,y_0)$ from $L(u)$ for all $u\in U$ that are
compatible at $z$ with at least $\frac9{10}|X_1|$ elements of $X_1$.
\end{enumerate}

\emph{The lists are correct.} If the free image of a word is deleted from the list
of its tuple in (i), then the word is nonadjacent to the chosen representative by
Lemma~\ref{lem:pairing}. A deletion in (ii) never concerns the free image and the
tuple of a word of the group, since otherwise (i) would have applied to $z$.

\emph{Progress.} Let $X_1$ and $X_1'$ be the sets before and after a round. We claim that
$|X_1'|\le\frac34|X_1|$ or that $X_0$ is empty after the round. Suppose first that (i) applied to at least half of the seeds. For
each of these seeds, $(h,z,y_1)$ is deleted from $L(u)$ for at least $\frac9{10}|X_1|$ elements
$u\in X_1$. On the other hand, for each $u\in X_1'$ this happens for fewer than $q/5$
seeds. So
\[
 \frac q2\cdot\frac9{10}|X_1|\le q\,|X_1\setminus X_1'|+\frac q5|X_1'|=
 q|X_1|-\frac{4q}5|X_1'| ,
\]
which gives $|X_1'|\le\frac{11}{16}|X_1|$. Suppose now that (ii) applied to at least half
of the seeds. Let $u\in U$. We show that there are at most $10a^4$ seeds $z$ at which
$u$ is compatible with fewer than $\frac9{10}|X_1|$ elements of $X_1$. This is clear if
$X_1=\emptyset$. Otherwise, for each such seed $u$ is incompatible with more than
$\frac1{10}|X_1|$ elements of $X_1$, while there are at most $a^4|X_1|$ pairs $(z,u')$
with $u'\in X_1$ such that $u$ and $u'$ are incompatible at $z$. Since
$10a^4\le q/20$, the element $(h,z,y_0)$ is deleted from $L(u)$ for at least
$\frac q2-\frac q{20}>\frac q5$ seeds. As $u$ was arbitrary, $X_0$ is empty after the round.

\emph{Conclusion.} Since $(3/4)^{t_0}|U|<1$, after $t_0$ rounds $X_0$ or $X_1$ is empty.
If $X_i=\emptyset$, then $i$ is a restricted side. There are at most $R\,Q_0\,q\,t_0=Q\,t_0$
representatives. The deletions in a round are determined by the set $X_1$, which is
determined by the earlier rounds, by the compatibility relations, and by the function
that maps each seed to the tuple $u_0$ of the chosen representative or records that (ii)
applied. So all lists are described by $Q\,t_0$ elements of a set of size $|U|+1$, that
is, by $O(Q\log^2(2|U|))$ bits.
\end{proof}

\begin{lemma}\label{lem:block}
Put $b'=2b$ and $B=Q^2$. With probability $1-o(1)$ over the indices and
seeds, the following holds for all $I$, profiles and subsets $W'$ of classes.
Choose representatives and lists as in Lemma~\ref{lem:orient} in every group.
Then, except for at most $Bm^{|A|}$ words, every word of $W'$ with no nonedge to
a representative can be assigned a candidate $p$ and a nonempty \emph{block}
$J\subseteq[d]\setminus(I\cup J_p)$ such that, among the words assigned $(p,J)$
with given letters on $J_p$, at most $2^{b'|J|}$ values of $x_J$ occur.
\end{lemma}
The point is that $J$ may meet $A$, and that predicting $x_J$ requires only the
letters on $I\cup J_p$ and the history, not the other letters of $A$.
\begin{proof}
Fix palettes and tables satisfying Lemma~\ref{lem:uniform}, and leave the
indices and seeds random. Consider one candidate $p$ and one group, with
$D=[d]\setminus S_p$. The free image of a word $x$ in the group is
$(h,z,F_{h,D}(x_D))$, where $(h,z)=(h_\gamma(x),z_\gamma(x))$ and $\gamma=\gamma(p)$. For
$v\in[m]^D$ let
\[
 M(v)=\max_{u\in U}\pr_{h,z}\big[(h,z,F_{h,D}(v))\in L(u)\big],
\]
with $(h,z)$ uniform and the lists fixed, and call $v$ \emph{bad} if
$M(v)>0.95$. No spread distribution is supported on the bad inputs. Indeed,
for every $h$ Lemma~\ref{lem:orient} gives a set $Y^h$ containing one element of every
orbit of $\tau$, so exactly half of $Y_D$, such that for all $y\in Y^h$ and $u\in U$ at
most $0.8q$ seeds $z$ satisfy $(h,z,y)\in L(u)$. Hence for every $v$
\[
 M(v)\le1-0.2\,\pr_h\big[F_{h,D}(v)\in Y^h\big] .
\]
If $v$ is random with a spread distribution, then by Lemma~\ref{lem:uniform} the
probability of $F_{h,D}(v)\in Y^h$, averaged over $h$, is at least $\frac12-0.01$. So
$\E M(v)\le1-0.2\cdot0.49<0.95$.

Cover the bad set as follows. The uniform distribution on a nonempty remainder
of the bad set is not spread, so there are a nonempty $J\subseteq D$ and a value on $J$
of mass more than $2^{-b|J|}$; remove all inputs with this value on $J$. Each such step
multiplies the size of the remainder by less than $1-2^{-b|J|}$, and the remainder
starts with at most $m^d$ elements, so every $J$ is used in at most
$1+2^{b|J|}d\ln m\le2^{b|J|}(1+d\ln m)\le2^{b'|J|}$ steps. Here we use that $1+d\ln
m\le2^b$, which holds for large $a$ since $b\ge a$, $d=O(a^2)$ and $\log m\le a^{5+\zeta}$. The cover is chosen once
for each group. A word whose projection to $D$ is bad for some candidate is
assigned that candidate and the block $J$ of the step that removes its
projection. The words assigned $(p,J)$ with given letters on $J_p$ belong to one
group, so at most $2^{b'|J|}$ values of $x_J$ occur among them.

It remains to bound the number of words of $W'$ that have no bad projection and no
nonedge to a representative. By Lemma~\ref{lem:orient} the free images of such a word
lie on the lists of its tuple, for all candidates. Suppose that there are more than
$Bm^{|A|}$ such words. Then $B$ of them, say $x_1,\dots,x_B$, have the same letters on
$A$. For each candidate these words lie in a single group, so a single description
of lists is relevant. We take a union bound over all choices of $I$, the
profile, distinct words $x_1,\dots,x_B$, tuples $u_1,\dots,u_B\in U$, and one
description of lists for every candidate. For a fixed choice, consider the event that for all
$t\in[B]$ and all candidates $p$ the free image of $x_t$ lies on the list of $u_t$ in the
description for $p$. We only need choices for which no $x_t$ has a bad projection with respect to
these lists. Then for each $t$ and $p$ the probability is at most $0.95$. The
candidates have distinct colours, so the $Ba^{10+\zeta}$ pairs
$(h_{\gamma(p)}(x_t),z_{\gamma(p)}(x_t))$ are independent, and the event has probability at
most $0.95^{Ba^{10+\zeta}}$. Here $u_t$ is part of the choice, and we do not condition on it being
the tuple of $x_t$. The number of choices is at most $2^{o(Ba^{10+\zeta})}$: the words and
tuples take $B(d\log m+a\log Q)=O(Ba^{7+\zeta})$ bits, the descriptions take
$a^{10+\zeta}\cdot O(Q\log^2(2Q^a))=o(B)$ bits, and $I$ and the profile take $O(a^{11+\zeta})=o(B)$ bits. Neither
the set $W'$ nor the history has to be specified.
\end{proof}

\section{The density lemma}\label{sec:density}

We now choose $C_0$ so large that, whenever $\log m\ge C_0a^2L$ and $a$ is large,
\begin{equation}\label{eq:C0}
 \log B,\quad12ab',\quad a^2\log q,\quad C_1a^2L\ \text{ are each at most }
 10^{-3}k\log m ,
\end{equation}
where $C_1$ is a constant, depending only on $\zeta$, that bounds the logarithm of the number of
records, designated profiles and choices of subsets used below, divided by
$a^2L$. This is possible since all these quantities are $O(a^2L)$ with constants independent
of $C_0$ and $m$; recall that $b'=2b=O(aL)$, $\log B=2\log Q$ and $\log q=5L$. We fix palettes,
tables, indices and seeds with $|V|\ge m^d/2$ and
satisfying Lemmas~\ref{lem:uniform} and~\ref{lem:block}.

\begin{lemma}[density lemma]\label{lem:density}
Every $W\subseteq V$ with $|W|\ge m^{d-a}$ contains a word with at least
$m^{-s-2k}|W|$ nonneighbours in $W$.
\end{lemma}

\begin{proof}
Suppose that every word of $W$ has fewer than $m^{-s-2k}|W|$ nonneighbours in
$W$, and let $X$ be uniform on $W$. Note that $p_J(v)\le m^{a-|J|}$ for every
$J$ and $v$, since a fibre over $J$ has at most $m^{d-|J|}$ elements. A fibre
over $I$ is \emph{heavy} if its mass is at least $m^{-k}$.

\emph{Step 1: assignments.} For every $I$ with $|I|<D_*$ and every designated
profile for $I$, partition each heavy fibre over $I$ into the at most $q^{a^2}$
intersections with classes, and apply Lemma~\ref{lem:block} to each of them as $W'$. Fix the
resulting representatives, lists, covers and assignments. A heavy fibre has at most
\[
 q^{a^2}\cdot a^{10+\zeta}\cdot m^s\cdot O(Q\log(2Q^a))\le m^{s+0.01k}
\]
representatives, since for each class and each candidate $p$ there are at most $m^s$ groups. The number of words with a nonedge to one of them is less than
$m^{s+0.01k}m^{-s-2k}|W|$, and there are at most $m^k$ heavy fibres over $I$.
Since $|A|\le0.6d$, the probability that $X$ lies in a heavy fibre over $I$ but
has no assignment is at most
\[
 m^k\big(m^{-1.99k}+q^{a^2}Bm^{|A|}/|W|\big)\le m^{-0.9k}.
\]
Assignments with $|J|>3a$ are also unlikely. Fix $I$, the designated profile, $p$ and
$J$. Given all letters outside $J$, which include those on $I\cup J_p$, and the
history, there are at most $2^{b'|J|}$ possible values of $x_J$. So the probability is
at most $m^{d-|J|}q^{a^2}2^{b'|J|}/|W|\le m^{a-|J|}q^{a^2}2^{b'|J|}\le m^{-a/2}$. By~\eqref{eq:C0} these bounds beat the
number $2^{O(a^2L)}$ of choices of $I$, designated profiles, $p$ and $J$.

\emph{Step 2: typicality.} Put $\eta=k/10$. For all disjoint $J,K\subseteq[d]$,
\begin{equation}\label{eq:typ}
 p_J(X_J\mid X_K)\ge m^{-|J|-\eta},
\end{equation}
except with probability $3^dm^{-\eta}=o(1)$: for fixed $J,K$ and $x_K$ the values of
$x_J$ with a smaller conditional probability have total conditional probability at most
$m^{|J|}m^{-|J|-\eta}$, and there are $3^d$ pairs.

A set $C$ is \emph{good} at a word $x$ if for every $Z\subseteq[d]\setminus C$
with $|Z|\le4a$ and $p_Z(x_Z)\ge m^{-3k}$,
\begin{equation}\label{eq:reserve}
 p_C(x_C\mid x_Z)\le m^{-|C|+\eta}.
\end{equation}
A pair $(C,Z)$ for which~\eqref{eq:reserve} fails is a \emph{violating pair};
$Z$ is its \emph{conditioning set}. Put $b_0=\lceil40a/k\rceil$. With
probability $1-o(1)$ the following two statements hold at $x=X$.
\begin{enumerate}
\item[(T1)] Any union of at most $b_0$ sets $Z$ with $|Z|\le4a$ and
$p_Z(x_Z)\ge m^{-3k}$ has at most $140a$ elements. Indeed, fix the sets, and suppose
that their union $U$ is larger. The value $x_U$ is determined by the values on the
sets. Each of these has at most $m^{3k}$ possibilities of mass at least $m^{-3k}$, so
the probability is at most $m^{3kb_0}m^{a-|U|}\le m^{-17a}$. This beats the number
$2^{O(a^2L)}$ of choices of the sets.
\item[(T2)] There is no sequence of $b_0$ violating pairs $(C_i,Z_i)$
such that each $C_i$ is disjoint from all $C_j$ and $Z_j$ with
$j<i$. Indeed, fix the pairs, and specify the letters outside $\bigcup C_i$ first and
then the letters on $C_1,C_2,\dots$ in this order. Since $Z_i$ is disjoint from $C_i$ and from all
$C_j$ with $j>i$, the letters on $Z_i$ are known when those on $C_i$ are specified, and
at most $m^{|C_i|-\eta}$ values of $x_{C_i}$ make the pair violating. So the
probability is at most $m^{d-b_0\eta}/|W|\le m^{a-b_0\eta}\le m^{-3a}\le2^{-3C_0a^3L}$. This beats the
number of choices of the pairs, which is at most $4^{db_0}=2^{O(a^3)}$.
\end{enumerate}
Further typicality statements are added in Steps~4 and~5. Fix a word $x\in W$
satisfying all of them; we derive a contradiction.

\emph{Step 3: attempts.} We run up to $2a$ \emph{attempts}. All of them
share a growing past (Section~\ref{sec:profiles}), initially empty. Each attempt
starts with a \emph{reserve} $C$ consisting of the $500$ elements of $250$ root pairs
that were not used by earlier attempts and are disjoint from the conditioning sets of earlier violating
pairs, and with an empty \emph{outside set} $K$, which is kept for the whole
attempt. The attempt consists of up to $2k$ \emph{runs}. Run $i$ starts with
an empty \emph{temporary set} $T$, which will only contain \emph{earlier hits}
$j_1,\dots,j_{i-1}$ of this attempt. Each \emph{step} of a run does the
following, with $I=K\cup T$.
\begin{enumerate}
\item If $C$ is not good at $x$, record a violating pair $(C,Z)$ and end the attempt.
Its conditioning set $Z$ need not be related to $K$.
\item Choose one of the $250$ root pairs of the attempt that contains no earlier hit
(fewer than $200$ pairs are excluded). If $\{e,e'\}$ is this pair, then its elements
\emph{select} the trees $\psi((I\cap R_0)\cup\{e\})$ and $\psi((I\cap R_0)\cup\{e'\})$. If both of its elements select trees
with full roots, end the attempt as \emph{blocked}. Otherwise let $e$ be an
element selecting a tree whose root is not full.
\item Let $F_0$ be the union of the conditioning sets of the earlier violating
pairs, and take the designated profile of the datum consisting of the current
past, $I$, $e$ and $F_0$. Take the candidate $p$ and block $J$
assigned to $x$ (Step~1), append the selection of $p$ to the past, and add its
quadruples to $C$; then $J_p\subseteq C$. If the enlarged $C$ is not good,
record a violating pair and end the attempt.
\item Add $J\setminus C$ to $K$; if now $|K|\ge D_*-2k$, the attempt ends with
\emph{overflow}. Call the points of $J\cap C$ that are not earlier hits
\emph{fresh}. If at least $k$ points are fresh, the attempt ends with a
\emph{large block}. If between $1$ and $k-1$ points are fresh, choose one of
them as the hit $j_i$ and end the run. If none is fresh, add $J\cap C$ to $T$ and
continue the run.
\end{enumerate}
At the end of a run $T$ is discarded. The attempt is \emph{complete} after $2k$
runs.

The existence of the objects used in a step is proved in Steps~4 and~5, by
induction along the process. When a step begins and $C$ is good, Step~4, applied to the
blocks processed so far, bounds $|K|$ and the mass $p_K(x_K)$, and item~1 of Step~5 bounds
$|T|$. Together they show that $|I|<D_*$ and that the fibre over $I$ is heavy. So $x$ has
an assignment with $|J|\le3a$, and the step can be carried out. The bounds that follow
are used only for the part of the process that has already been carried out.

We record some properties. The outside set is disjoint from $C$, since later
quadruples avoid $I\supseteq K$. Every $J_p$ avoids all earlier hits: hits that
are root positions are avoided by the choice of the root pair, and hits that
are quadruple points are past selections. Each step that does not end its run
increases $K$ or $T$, since $J$ is disjoint from $I\cup J_p$. In every attempt
the total number of positions in the blocks, counted with repetition, is at most
$12a$: outside positions contribute at most $6a$ including a final overshoot,
earlier hits at most $4k^2$ (each occurs in at most one block of a run, since afterwards
it lies in $T\subseteq I$ or the run ends), fresh
points at most $2k^2$, and the last block at most $3a$. The blocks are nonempty, so an
attempt has at most $12a$ steps, and the past never exceeds $2a\cdot12a<30a^2$
selections. The earlier violating pairs satisfy the disjointness condition in (T2),
since quadruples avoid $F_0$ and all past selections. So there are always fewer than
$b_0$ of them, and $|F_0|\le140a$ by (T1), as required for a datum. All histories needed are histories on $P_F$
for the set $F$ of outside positions and earlier hits, with $|F|\le7a$.

A \emph{record} of an attempt consists of the past before the attempt, $F_0$,
its starting pairs, and for each step the root choice, the candidate index,
the ordered positions of the block, the hits and the run boundaries. The
designated profiles used are determined by the record, so the number of possible
records is $2^{O(a^2L)}$.

\emph{Step 4: outside letters.} Given $x_C$ for the current reserve, every
prefix $K'$ of the sequence of outside positions (ordered by step, and
increasingly within a block) can be decoded from a list of at most
\[
 2^{O(a^2L)}q^{a^2}2^{12ab'}\le m^{k/20}
\]
possibilities: guess the record, the stopping position and the history on
$P_F$, and decode the blocks one after another using Lemma~\ref{lem:block},
the letters of $J_p\subseteq C$ and the letters of $I$, which are earlier outside
letters or lie in $T\subseteq C$; for the last,
partial block pay for its whole list. Considering all records, even those not
realised, we obtain for all disjoint $C,K'\subseteq[d]$ and every value of $x_C$ a list of
at most $m^{k/20}$ values of $x_{K'}$. We add to the typicality statements that
$p_{K'}(x_{K'}\mid x_C)\ge m^{-\eta}$ whenever $x_{K'}$ lies on the list for $x_C$. This
fails with probability at most $4^dm^{k/20-\eta}=o(1)$.

We claim that every prefix $K'$ of length at most $D_*-2k$ has
$p_{K'}(x_{K'})\ge m^{-k/2}$. By induction, if the preceding prefix has mass
at least $m^{-k/2}$, then by~\eqref{eq:typ} the next one has mass at least
$m^{-k/2-1-\eta}\ge m^{-3k}$. It has at most $4a$ elements and is disjoint from
the current reserve $C$, so it qualifies as $Z$ in~\eqref{eq:reserve}. As
$C$ is good, Bayes' formula and~\eqref{eq:typ}, applied to $C$ and the empty set, give
\[
 p_{K'}(x_{K'})=\frac{p_{K'}(x_{K'}\mid x_C)\,p_C(x_C)}{p_C(x_C\mid x_{K'})}
 \ge\frac{m^{-\eta}\cdot m^{-|C|-\eta}}{m^{-|C|+\eta}}=m^{-3\eta}\ge m^{-k/2}.
\]
A prefix of length $D_*-2k$ would have mass at most $m^{a-(D_*-2k)}=m^{-2k}<m^{-k/2}$,
so overflow does not occur. In particular $|K|<D_*-2k$ at all times, and
$p_K(x_K)\ge m^{-k/2}$.

\emph{Step 5: decoding inside the reserve.} Suppose that, for given $C$ and
$K$, a procedure specified by a record (with at most $2^{O(a^2L)}$ further
choices) recovers a specified set $D\subseteq C$ of at least $k/4$ letters from
$x_K$, $x_{C\setminus D}$, the history and one list choice per block. Then at
most $2^{O(a^2L)}q^{a^2}2^{12ab'}m^{|C|-k/4}\le m^{|C|-k/5}$ values of $x_C$ are
possible given $x_K$. Given $x_K$, the probability that $x_C$ is one of these values and
satisfies~\eqref{eq:reserve} with $Z=K$ is at most
$m^{|C|-k/5}m^{-|C|+\eta}=m^{-k/10}$. We add to the typicality
statements that this never happens, for all disjoint $C$, $K$ and the three procedures
below; this costs $4^dm^{-k/10}=o(1)$. We use these procedures at moments when the reserve
$C$ is good and contains all sets $J_p$ of the attempt so far. Then $C$ is disjoint
from $K$, and by Step~4 the outside set $K$ qualifies as $Z$ in~\eqref{eq:reserve}. So the
existence of such a procedure is a contradiction.
\begin{enumerate}
\item \emph{Temporary sets are small.} Replay the current run up to the
current step. Every $J_p$ of the run avoids the earlier hits, hence $T$, and the
letters of $K$ are given. Recover the letters of $T$ in the order in which they
entered, from the block lists. Hence $|T|<k/4$, and by~\eqref{eq:typ}
$p_{K\cup T}(x_{K\cup T})\ge m^{-k/2-|T|-\eta}>m^{-k}$. So the fibre over
$I=K\cup T$ is heavy, $|I|<D_*$, and the assignment in Step~3 exists, with
$|J|\le3a$.
\item \emph{No large block.} The fresh points of a large block lie in $C$, but not
in $J_p$ or $I$, where $I\cup J_p$ is the set whose letters are used to predict the
block. So these at least $k$ letters can be recovered from the list of the block.
\item \emph{No complete attempt.} Suppose that all $2k$ runs are completed. For a
hit $j_i$ let $f(i)$ be the largest $h\ge i$ such that $j_i$ lies in the
temporary set $T_h$ just before the last assignment of run $h$ (and $f(i)=i$ if
there is none). Joining $i$ to $f(i)$ whenever $f(i)>i$ gives a forest, since
the smallest index on a cycle would have two larger neighbours, while every index is
joined to at most one larger one. A forest is bipartite, so we can choose a set
$D_0$ of $k$ indices, no two of them joined, and recover $\{j_i:i\in D_0\}$ by going through $h=2k,2k-1,\dots,1$. If
$h\notin D_0$, replay run $h$ up to its last assignment. All letters of its
sets $J_p$ are known: these sets avoid the hits $j_1,\dots,j_{h-1}$, the hit $j_h$ is not
selected, and later selected hits are already recovered. The selected hits that enter
$T$ during the replay have $f(i)\ge h$; those with $f(i)>h$ are already recovered,
and those with $f(i)=h$ are recovered now, from the block with which they enter. If
$h\in D_0$, then no selected hit $j_i$ with $i<h$ has $f(i)=h$, so all letters of $T_h$ are known. If
$f(h)=h$, recover $j_h$ from the last list of run $h$; its set $J_p$ avoids
$j_1,\dots,j_{h-1}$ and also $j_h$, which lies in the block. If $f(h)>h$, then $j_h$
was recovered at time $f(h)$, since $f(h)\notin D_0$.
\end{enumerate}

\emph{Step 6: counting attempts.} By Steps~4 and~5 every attempt ends with a
violating pair or a blockage. The past has fewer than $30a^2$ selections, and
the starting pairs of at most $2a$ attempts exclude at most $500a$ root pairs plus
at most $140a$ pairs meeting conditioning sets (by (T1)), out of $1000a$. So we can start
$2a$ attempts. The
reserves of different attempts are disjoint from each other and from earlier
conditioning sets, since quadruples avoid all past selections and $F_0$. By
(T2) fewer than $b_0$ attempts end with a violating pair. Each blockage
exhibits a root pair $\{e,e'\}$ of its attempt such that both trees
$\psi((I\cap R_0)\cup\{e\})$ and $\psi((I\cap R_0)\cup\{e'\})$ have full roots;
their difference is $w_e-w_{e'}$. Fullness only grows, so all these root pairs
have $w_e-w_{e'}\in\mathcal F-\mathcal F$ for the final set $\mathcal F$ of
trees with full roots, which has fewer than $a/100$ elements by
Lemma~\ref{lem:potential}. The root pairs of different blockages are
different, so by Lemma~\ref{lem:weights} there are fewer than $a$ blockages.
Hence there are fewer than $b_0+a<2a$ attempts, a contradiction.
\end{proof}

\section{Proof of Theorems~\ref{thm:main} and~\ref{thm:tradeoff}}\label{sec:proof}

\begin{proof}[Proof of Theorem~\ref{thm:tradeoff}]
Let $\zeta\ge0$ be given, let $C_0$ be the constant chosen in Section~\ref{sec:density}, and let $a_0$ be so large
that all statements above hold for $a\ge a_0$. Let $C\ge2C_0$, let $a\ge a_0$, and let
$Ca^2\log a\le M\le a^{5+\zeta}$. Since $L\le2\log a$, the alphabet size $m=2^M$ is allowed in
Section~\ref{sec:forest}. Fix all data as in Section~\ref{sec:density}, let $n\le2^{aM}=m^a$, and let $G$ be the graph induced on a
uniformly random set of $n$ words in $V$; note that $n\le m^a\le|V|$. Put
$h_*=m^{s+2k+1}$, $w_0=m^{d-a}$ and $t_*=2a$.

\emph{Containers.} Let $K$ be a clique of size $(1+t_*)h_*$ in the graph on $V$.
Start with $Z=V$. Repeatedly delete from $Z$ a vertex of minimum degree in
the graph induced on $Z$, with a fixed rule for ties, until a vertex of $K$ is
deleted; record this vertex and replace $Z$ by its neighbours in the remaining set. Do
this $h_*$ times. If $|Z|\ge w_0$ just before a recorded vertex is deleted, then some
vertex of $Z$ has at least $m^{-s-2k}|Z|$ nonneighbours in $Z$ by
Lemma~\ref{lem:density}. The recorded vertex has minimum degree, so it has at least as many, and
$|Z|$ is multiplied by at most $1-m^{-s-2k}$. Since
$(1-m^{-s-2k})^{h_*}m^d\le e^{-m}m^d\le w_0$, at the end $|Z|\le w_0$. The final $Z$ is
determined by the set of the $h_*$ recorded vertices, since the procedure can be repeated
with this set in place of $K$, and it contains the remaining $t_*h_*$ vertices of $K$.

\emph{Sampling.} A given set of $j$ words in $V$ is contained in the random set with probability at
most $(n/|V|)^j$. Hence the expected number of cliques of size $(1+t_*)h_*$ in
$G$ is at most
\[
 |V|^{h_*}\binom{w_0}{t_*h_*}\Big(\frac n{|V|}\Big)^{(1+t_*)h_*}\le
 n^{h_*}\Big(\frac{e\,w_0\,n}{t_*h_*\,|V|}\Big)^{t_*h_*}
 \le\Big[m^a\Big(\frac{2e}{t_*h_*}\Big)^{t_*}\Big]^{h_*}\le\big[m^{a-t_*}\big]^{h_*}<1,
\]
using $n\le m^a$, $|V|\ge m^d/2$, $w_0=m^{d-a}$ and $2e/(t_*h_*)\le m^{-1}$. Fix a sample
with $\omega(G)<(1+t_*)h_*$.

\emph{Conclusion.} By Lemma~\ref{lem:norotation}, $G$ is rotation-free and
$\alpha(G)\le2^{4a+1}$, since both properties pass to induced subgraphs. Moreover
$\omega(G)\le(1+2a)\,m^{s+2k+1}\le2^{CM}$ if $C$ is large enough, since $s$ and $k$ depend only on $\zeta$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Apply Theorem~\ref{thm:tradeoff} with $\zeta=0$ and $M=\lceil Ca^2\log a\rceil$, where $a$ is the least integer
with $a\ge a_0$ and $aM\ge N$; here we may assume that $a_0$ is so large that $M\le a^5$ for all $a\ge a_0$. If $n$ is large, then $a>a_0$, and $N$ lies between the values of $aM$ for
$a-1$ and for $a$. So $N=\Theta(a^3\log a)$ and $\log N=\Theta(\log a)$, which gives $a=\Theta\big((N/\log N)^{1/3}\big)$. Hence
\begin{align*}
 \log\alpha(G)&\le4a+1=O\big((N/\log N)^{1/3}\big),\\
 \log\omega(G)&\le CM=O(a^2\log a)=O\big(N^{2/3}(\log N)^{1/3}\big).\qedhere
\end{align*}
\end{proof}

\section{Consequences}\label{sec:conseq}

\subsection{The asymmetric Erd\H{o}s--Hajnal theorem}

\begin{proof}[Proof of Theorem~\ref{thm:tight}]
The upper bound is the theorem of Fox and Sudakov~\eqref{eq:FS}. For the lower bound let $C_1$ be
the constant $C$ of Theorem~\ref{thm:tradeoff} for the given $\zeta$. Put
\[
 a=\Big\lfloor\frac{\log s-2}4\Big\rfloor\qquad\text{and}\qquad M=\Big\lceil\frac{\log t}{C_1}\Big\rceil-1 .
\]
Then $2^{4a+1}<s$ and $2^{C_1M}<t$. For large $s$ we have $a\ge\frac18\log s$ and $M\ge\frac1{2C_1}\log t$. So if $C$
is large in terms of $C_1$, the assumption $\log t\ge C(\log s)^2\log\log s$ gives $M\ge C_1a^2\log a$, and
$\log t\le(\log s)^\zeta$ gives $M\le(\log s)^\zeta\le a^{5+\zeta}$ for large $s$. By Theorem~\ref{thm:tradeoff} there is a rotation-free,
and hence $H$-free, graph $G$ on $2^{aM}$ vertices with $\alpha(G)<s$ and $\omega(G)<t$. Therefore
\[
 \log r_H(s,t)\ge aM\ge\frac1{16C_1}\log s\,\log t .\qedhere
\]
\end{proof}

If $\overline H$ admits a rotation, we apply the theorem to $\overline H$ and take complements. This exchanges $\alpha$ and $\omega$.

\subsection{Colouring}

\begin{proof}[Proof of Corollary~\ref{cor:chi}]
Let $C$ be the constant of Theorem~\ref{thm:tradeoff} for $\zeta=0$. Put $M=\lfloor(\log w)/(2C)\rfloor$, and let $a$ be the
largest integer with $Ca^2\log a\le M$. Then $a=\Theta\big((\log w/\log\log w)^{1/2}\big)$, and $M\le a^5$ for large $w$. By
Theorem~\ref{thm:tradeoff} there is a rotation-free graph $G_0$ on $2^{aM}$ vertices with
\[
 \omega(G_0)\le2^{CM}\le\sqrt w\qquad\text{and}\qquad
 \chi(G_0)\ge\frac{2^{aM}}{\alpha(G_0)}\ge2^{aM-4a-1} .
\]
Here $aM=\Theta\big((\log w)^{3/2}/(\log\log w)^{1/2}\big)$. Let $G$ be the disjoint union of $G_0$ and a clique on $w$ vertices, so that
$\omega(G)=w$ and $\chi(G)\ge\chi(G_0)$. Tokens never leave their component, and in a rotation every token visits
the initial positions of all three tokens. So in a rotation of $G$ all tokens lie in one component. This is not the clique,
because the tokens occupy an independent set, and it is not $G_0$, which is rotation-free. So $G$ is rotation-free.
\end{proof}

\subsection{R\"odl's theorem}
For a graph $H$ and $0<\eps<\frac12$ let $\delta_H(\eps)$ be the largest $\delta$ such that every $H$-free graph $G$ has
an induced subgraph on at least $\delta|V(G)|$ vertices whose edge density is at most $\eps$ or at least $1-\eps$.
R\"odl~\cite{Rodl} proved that $\delta_H(\eps)>0$. Fox and Sudakov~\cite{FS08} showed that
$\log(1/\delta_H(\eps))=O_H(\log^2(1/\eps))$, and by~\cite{BNSS} this can be improved to
$O_H\big(\log^2(1/\eps)/\log\log(1/\eps)\big)$. As we saw in the introduction, the conjectured bound $O_H(\log(1/\eps))$ is false for
graphs that admit a rotation. With the graphs of~\cite{DMWZ} the proof below gives a lower bound with exponent $100/99$; our graphs
improve this to $3/2$, up to a factor $(\log\log(1/\eps))^{1/2}$.

\begin{corollary}\label{cor:rodl}
Suppose that $H$ or $\overline H$ admits a rotation. Then for all sufficiently small $\eps>0$
\[
 \log\frac1{\delta_H(\eps)}\ge c\,\frac{(\log(1/\eps))^{3/2}}{(\log\log(1/\eps))^{1/2}} ,
\]
where $c>0$ is an absolute constant.
\end{corollary}
\begin{proof}
Since $\delta_H=\delta_{\overline H}$, we may assume that $H$ admits a rotation. Let $G_0$ be the graph from the proof of
Corollary~\ref{cor:chi} for $w=\lfloor1/(4\eps)\rfloor$, let $n$ be its number of vertices, and put
$h=\max\{\alpha(G_0),\omega(G_0)\}$. For small $\eps$ we have $h\le1/(4\eps)$ and
$\log n\ge c'(\log\frac1\eps)^{3/2}(\log\log\frac1\eps)^{-1/2}$ with an absolute constant $c'>0$, so in particular $2h\le\sqrt n$. Let $U$ be a set of vertices that induces a subgraph of density at most
$\eps$. The average degree in this subgraph is at most $\eps|U|$. So by Tur\'an's theorem it has an independent set of size at least
\[
 \frac{|U|}{1+\eps|U|}\ge\min\Big\{\frac{|U|}2,\frac1{2\eps}\Big\} .
\]
Since $1/(2\eps)>h$, we get $|U|\le2h$. The same bound holds if the density is at least $1-\eps$, by considering the
complement. Hence $\delta_H(\eps)\le2h/n\le n^{-1/2}$.
\end{proof}

\subsection{Tournaments}
For a tournament $S$, we call a tournament \emph{$S$-free} if it has no subtournament isomorphic to $S$. The analogue of the
Erd\H{o}s--Hajnal conjecture asked for a transitive subtournament with $n^{c(S)}$ vertices in every $S$-free
tournament on $n$ vertices. The bound~\eqref{eq:BNSS} also holds in this setting~\cite{BNSS}. For almost every $S$ we obtain an upper bound with
exponent $2/3$; the graphs of~\cite{DMWZ} would give $99/100$ in the same way.

\begin{corollary}\label{cor:tournaments}
For almost every tournament $S$ the following holds. For every sufficiently large $n$ there is an $S$-free tournament on $n$ vertices in which every
transitive subtournament has at most $\exp\big(O((\log n)^{2/3}(\log\log n)^{1/3})\big)$ vertices.
\end{corollary}
\begin{proof}
For a tournament $T$ and a linear order $<$ on its vertices, let $B(T,<)$ be the graph on the same vertices in which
$u<v$ are adjacent if the arc between them goes from $u$ to $v$.

We first show that for almost every tournament $S$ on $k$ vertices, $B(S,<)$ contains an induced $C_7$ for every
linear order $<$. Fix the order, and let $S$ be uniformly random. Then $B(S,<)$ is a uniformly random graph.
There are $\Omega(k^2)$ sets of seven vertices, any two of which share at most one vertex. These sets induce a $C_7$ independently
and with the same positive probability. So $B(S,<)$ has no induced $C_7$ with probability $e^{-\Omega(k^2)}$. This beats the
number $k!$ of orders.

Let $S$ be such a tournament. Let $G$ be the graph of Theorem~\ref{thm:main}, fix any linear order $<$ on its vertices, and let $T$ be the
tournament with $B(T,<)=G$. If $T$ contained a copy of $S$, then $G$ would contain an induced copy of $B(S,<')$ for some
order $<'$, and hence an induced $C_7$. This is impossible, since $G$ is rotation-free. So $T$ is $S$-free. The vertex set $U$ of a transitive subtournament of $T$ carries two linear orders, namely $<$ and the order
defined by the arcs. A set on which they agree is a clique of $G$, and a set on which they are opposite is an
independent set. So $|U|\le\alpha(G)\,\omega(G)$ by the Erd\H{o}s--Szekeres theorem.
\end{proof}

\section{Concluding remarks}\label{sec:remarks}

\paragraph{Why the method stops at $2/3$.} Suppose that labels are determined
by answers to set queries, and that for every $I$ with $|I|\le a$ an active extension of size $|I|+s$ with a label
outside $P_I$ is required. Run the queries on the full set $[d]$, and let $Z$ be
the union of the queries seen. Every superset of $Z$ gives the same answers, so
it has the same label. If $|Z|\le a$, then every extension of $I=Z$ has this label, and
all its child indices lie in $I$, so $I$ has no extension with a label outside
$P_I$. So some region has more than $a$ coordinates, and a full transposition
matrix on it costs $\log Q_0\ge a^2\log\beta$ bits, where $\beta$ is at least a
power of $a$. Since the density argument
needs $\log m=\Omega(\log Q_0)$ and the cliques have $\log\omega=\Omega(\log m)$,
while $\log n\approx a\log m$, the estimate $\max\{N/a,\,a^2\log
a\}=\Omega(N^{2/3}(\log N)^{1/3})$ shows that this accounting cannot give a
better power. This is a limitation of the method, not a lower bound for
rotation-free graphs: a power improvement would require replacing the full
matrix test, and then revisiting the costs of the histories and the blocks.

\paragraph{Between the two regimes.} Let $H$ be a graph that admits a rotation, and consider $H$-free graphs on $n$ vertices with
$\log\alpha\le(\log n)^x$. For fixed $0<x<\frac13$, Theorem~\ref{thm:tradeoff} and~\eqref{eq:FS} determine the
smallest possible $\log\omega$ up to a constant factor that depends on $H$ and $x$. It is $\Theta((\log n)^{1-x})$. On the diagonal the
situation is different: if $\log\alpha$ and $\log\omega$ are equal, then~\eqref{eq:BNSS} shows that their product is at least
$c_H\log n\log\log n$. So the bound~\eqref{eq:FS} ceases to be tight somewhere between $x=\frac13$ and the
diagonal. It would be interesting to determine where and how, and
to find the optimal exponent of $\log n$ in Corollary~\ref{cor:main}, which lies between $1/2$ and $2/3$.

\paragraph{Very small independent sets.} In Theorem~\ref{thm:tight} the clique number is at most quasipolynomial
in the bound $s$ on the independence number, and the implicit constant deteriorates as $\zeta$ grows. Is the theorem of Fox and
Sudakov also tight if $s$ is a large constant and $t$ tends to infinity? In other words, for a graph $H$ that admits a rotation, is there $c>0$ such that
$r_H(s,t)\ge t^{\,c\log s}$ for every large fixed $s$ and all $t\ge t_0(s)$?

\paragraph{Colouring.} Corollary~\ref{cor:chi} does not exclude an upper bound of the form
$\chi(G)\le\exp\big((\log\omega(G))^{O(1)}\big)$ for $T$-free graphs. We do not know whether such a bound holds for every tree $T$.

\section*{Use of AI}
The proof and corresponding write-up were developed by GPT6.3 Astra, Opus 5.5
and Opus 5.6 under Jorik Jooken's direction. The first version of this paper
is not yet written in a form that makes it easily accessible for human
understanding.

\end{document}